\documentclass[a4paper]{amsart}

\usepackage{xcolor}
\usepackage{booktabs}
\usepackage{hyperref}
\hypersetup{colorlinks=true,
	linkcolor=blue!50!black,
	citecolor=blue!50!black,
	urlcolor=blue!50!black,
	filecolor=blue!50!black,
	pdfborder={0 0 0},
	pdftitle={Stark units for real quadratic fields and reciprocity laws},
}

\usepackage[a4paper,margin=0.9in]{geometry}
\usepackage{amssymb,amsfonts,amsmath,amsthm}
\usepackage{mathtools}
\usepackage{tikz}
\usepackage{needspace,microtype}

\newcommand{\ol}[1]{\overline{#1}}

\newcommand*\ang[1]{\langle#1\rangle}

\newcommand{\sm}{\smallsetminus}

\newcommand{\CC}{\mathbb{C}}

\newcommand{\QQ}{\mathbb{Q}}
\newcommand{\RR}{\mathbb{R}}

\newcommand{\ZZ}{\mathbb{Z}}

\newcommand{\eps}{\varepsilon}
\renewcommand{\phi}{\varphi}

\newcommand{\fa}{\mathfrak{a}}

\newcommand{\fp}{\mathfrak{p}}

\newcommand{\fm}{\mathfrak{m}}

\newcommand{\ee}{\mathbf{e}}

\title{Stark units for real quadratic fields and reciprocity laws}
\date{10 October 2026}

\newtheorem{theorem}{Theorem}
\newtheorem{proposition}{Proposition}
\newtheorem{lemma}{Lemma}

\theoremstyle{definition}
\newtheorem{definition}{Definition}

\newtheorem{corollary}{Corollary}

\usepackage{enumitem}
\newlist{thmenum}{enumerate}{1}
\setlist[thmenum]{
	label=\upshape(\roman*),       
	ref=\thetheorem.(\roman*),     
	leftmargin=*,                 
	itemsep=1.5pt,
	topsep=2pt,
	partopsep=0pt,
	parsep=0pt
}

\begin{document}
\begin{abstract}
We prove that every value of the arithmetic finite quantum dilogarithms
constructed in~\cite{RW26} is an algebraic unit, and determine the
Artin action for arbitrary quadratic pseudolattices. In particular,
the associated Stark units belong to the predicted ray class fields and
have the predicted Galois action. We use finite Fourier transforms and
distribution relations to obtain Frobenius congruences. 
We also give conductor bounds for individual values and obtain the
unitary conjugates needed for Zauner's conjecture.
\end{abstract}
\maketitle
\setcounter{tocdepth}{1}
\tableofcontents

\section{Disclaimer}

This document and the arguments it contains (with the sole exception of this disclaimer and Section 3) were generated by large language models (LLMs) and edited by humans.
We (DR and CW) created this document in response to a communication we received from an independent researcher Imran Zaidi (on Sept. 29, 2026) claiming that he had a proof, obtained with the assistance of
LLMs and based on the results of~\cite{RW26}, of some of the remaining parts of rank one abelian Stark's conjectures for real quadratic fields\footnote{Specifically, he obtained a $p$-adic unit condition for $p\ge7$, Frobenius congruences for inert primes in the same range, as well as Zauner's conjecture in all even dimensions $d$ for which neither $d+1$ nor $d-3$ is a perfect square.}.
While the proof seemed correct, it was not presented in a format that was easy or fun to check.
We were left with three choices: do nothing, continue working at our pace and ignore LLM assisted proofs, or make our own LLM assisted proof.
The first option was unacceptable based on the importance of the problem, and the second, while the most fun, was difficult to motivate given the circumstances.
Based only on~\cite{RW26} and a few initial ideas on how the proof of reciprocity laws could work, we used an LLM to generate an independent document presenting complete reciprocity laws for Stark units in a form that would be more palatable to mathematicians. The initial proof presented here was generated on Sept.~30, 2026, and we spent the following days checking the arguments and polishing the exposition into something we hope is pleasant to read.
These arguments complete the work started in~\cite{RW26} and constitute an answer to Hilbert's 12th problem for the case of real quadratic fields.
Having said that, much of the proof is based on various ad hoc tricks; a more conceptual understanding of what is going on has yet to appear.
While the new mathematical landscape is strange and evolving at rapid speed, it should not be lost that these are beautiful results for everyone to enjoy. 

The mathematical content is unchanged from the
\href{https://www.danrad.net/papers/stark-reciprocity.pdf}
{version dated 4 October 2026 on DR's website}.

\section{Introduction}
In~\cite{RW26}, the algebraicity of certain special
values of the modular quantum dilogarithm related to Stark units was proved by showing that these special values satisfy a hugely overdetermined system of explicit algebraic equations.
In this document, we prove that these values are units and determine their Galois action by exploiting the basic properties of the varieties defined by these equations.

To state our results, it will be convenient to index the relevant special values by pseudolattices (see~\S\ref{sec:pseudolattices}). Let \(K\subseteq\mathbb R\) be a real quadratic field, let \(I\subseteq K\) be a free abelian subgroup of rank two (a pseudolattice), and let
\(\varepsilon>1\) be a totally positive unit with
\(\varepsilon I=I\). (We will sometimes call $\varepsilon$ a period of~$I$.) To $(I,\eps)$ we associate a function~\(E_{I,\varepsilon}\) on the finite subgroup of \(K/I\) fixed by
multiplication by \(\varepsilon\):
$$
 G_{I,\varepsilon}=(\varepsilon-1)^{-1}I/I.
$$
To define these values, choose an oriented basis
\((\beta_1,\beta_2)\) of \(I\), with \(\beta_2\) totally positive.
Multiplication by \(\varepsilon\) is represented by a hyperbolic
matrix \(\gamma\in\mathrm{SL}_2(\mathbb Z)\), with attractive fixed
point \(\tau=\beta_1/\beta_2\). In the notation at the end of
\cite[Section~4.3]{RW26}, we set
$$
 E_{I,\varepsilon}(x)=F_\gamma(x/\beta_2).
$$
Here \(F_\gamma\) is obtained by evaluating the modular quantum
dilogarithm at \(\tau\), with the Dedekind eta multiplier included.
The argument \(x/\beta_2\) is a torsion point modulo
\(\mathbb Z\tau+\mathbb Z\). At zero we use the normalization
\(E_{I,\varepsilon}(0)=\sqrt\varepsilon\). The values are independent
of the chosen basis and representatives (we give the full definition
in Section~\ref{sec:pseudolattices} and verify the change-of-basis
formula in Appendix~\ref{sec:mixed-homothety}).

We use arithmetic Artin symbols, so that reduction of
\(\operatorname{Art}(\mathfrak p)\) acts by the
\(N\mathfrak p\)-th power.

\begin{theorem}[Units and inert Frobenius]\label{thm:main-units}
Every value \(E_{I,\eps}(x)\) is an algebraic unit. If the odd prime
\(p\) is inert in \(K\), then at every prime \(\mathfrak m\) above \(p\),
$$
 E_{I,\eps}(px)\equiv E_{I,\eps}(x)^{p^2}\pmod{\mathfrak m}.
$$
\end{theorem}

For reciprocity, we use the multiplier order
\(\mathcal O=(I:I)=\mathbb Z+c\mathcal O_K\). Write
\(H_{\mathcal O,d}^+\) for its narrow ray class field modulo
\(d\mathcal O\), defined in Section~\ref{sec:exact-ray-reciprocity}.
For an invertible \(\mathcal O\)-ideal \(\fa\) prime to \(c\),
we write \(\operatorname{Art}(\fa)\) for the Artin symbol of
\(\fa\mathcal O_K\).

\begin{theorem}[Artin reciprocity]\label{thm:main-artin}
Let \(I\subseteq K\) be a pseudolattice with multiplier order
\(\mathcal O=\mathbb Z+c\mathcal O_K\), and let
\(x\in G_{I,\eps}\) have additive order \(d\). Then
$$
 \frac{E_{I,\eps}(x)}{E_{I,\eps}(0)}\in H_{\mathcal O,d}^+,
 \qquad
 \operatorname{Art}(\fa)\left(\frac{E_{I,\eps}(x)}{E_{I,\eps}(0)}\right)
 =\frac{E_{\fa^{-1}I,\eps}(x)}{E_{I,\eps}(0)}
$$
for every integral invertible \(\mathcal O\)-ideal \(\fa\) prime
to \(cd\). In particular, if \(p\nmid cd\) splits in \(K\), then
at every prime \(\mathfrak m\) above a prime ideal
\(\fp\subseteq\mathcal O\) of norm \(p\),
$$
 \frac{E_{\fp^{-1}I,\eps}(x)}{E_{I,\eps}(0)}
 \equiv\left(\frac{E_{I,\eps}(x)}{E_{I,\eps}(0)}\right)^p
 \pmod{\mathfrak m}.
$$
\end{theorem}

If \(H_n^+\) denotes the narrow ray class field of
\(n\mathcal O_K\), then
$$
 H_d^+\subseteq H_{\mathcal O,d}^+\subseteq H_{cd}^+.
$$
When \(I\) is an \(\mathcal O_K\)-ideal, we have \(c=1\)
and recover the modulus \(d\mathcal O_K\).

We divide by \(E_{I,\eps}(0)=\sqrt\eps\) to remove a possible
quadratic sign. The value $E_{I,\eps}(0)$ is $\sqrt{\eps}$ independently of~\(I\), but applying an Artin automorphism over~$K$ may change its
sign. Equivalently, in a common abelian extension containing the values, we have
$$
 \operatorname{Art}(\fa)\bigl(E_{I,\eps}(x)\bigr)
 =\frac{\operatorname{Art}(\fa)(\sqrt\eps)}{\sqrt\eps}
   E_{\fa^{-1}I,\eps}(x)
$$
for integral invertible \(\mathcal O\)-ideals prime to \(cd\) and to the
conductor of that extension.
If \(\sqrt\eps\in K\), the sign is one, so we may omit the
normalization in the reciprocity law.

For Stark's conjectures~\cite{Sta76,Sta80}, let \(\epsilon_b\) denote
the positive Stark number indexed by
\(b\in\operatorname{Cl}_{\mathfrak f\infty_2}(K)\), where
\(\mathfrak f\) is a proper nonzero ideal and \(\infty_1\) is the
selected real embedding. We recall its definition and its relation to
\(E\) in Section~\ref{sec:sharp-stark-reciprocity}.

\begin{theorem}[Stark reciprocity]\label{thm:main-stark}
Let \(H=H_{\mathfrak f\infty_2}\). Then
$$
 \epsilon_b\in\mathcal O_H^\times,
 \qquad \operatorname{Art}(\fa)(\epsilon_b)=\epsilon_{b[\fa]}
 \qquad ((\fa,\mathfrak f)=1).
$$
Every conjugate extending \(\infty_1\) is positive, and every conjugate
extending \(\infty_2\) has absolute value one.
\end{theorem}

We determine the field generated by these units in
Proposition~\ref{prop:generated-field-final}. In
Subsection~\ref{sec:unitary-zauner}, we recall how to obtain unitary
conjugates from reciprocity laws and apply them to Zauner's conjecture.

The key ingredient in the proofs is the periodicity of the valuation function $x\mapsto v(E(x))$ 
under translation by $G[p]$ when $G[p]\cong\ZZ/p\ZZ$ and $v$ is a place 
above~$p$ (see Theorem~\ref{thm:local-cyclic-translation}, whose proof uses the 
pentagon relation for~$E$). Together with the distribution relations, this translation invariance implies that all values are units. At an inert prime, distribution over 
cyclic subgroups gives the Frobenius congruence. At a split rational 
prime~$p$, the same argument gives one of two possible congruences, 
corresponding to the two prime ideals of~\(K\) above~$p$. Chebotarev’s theorem then determines the Artin action up to the same ambiguity, which we resolve using homotheties with different signs at the two real places. 
For this application of Chebotarev's theorem, congruences at all but finitely many split rational primes suffice.

The required results from~\cite{RW26} are the algebraicity theorem, the functional equations for finite quantum dilogarithms, 
and the theorem on units at~$2$ (Theorems~1--2 and Section~5.2). We also use basic results from class field theory~\cite{Milne,Neu99}.

\section{Finite quantum dilogarithms on pseudolattices}
\label{sec:pseudolattices}
We now give the pseudolattice formulation in detail and collect the
identities used in the proofs. Let \(K\subseteq\mathbb R\) be a real
quadratic field, and write \(x'\) for the conjugate of \(x\in K\).
For a subset \(X\subseteq K\), let \(X_+\) denote its totally positive
elements.

Following Manin~\cite{Man04}, we call an additive subgroup \(I\subseteq K\)
a \emph{pseudolattice} if it is free of rank two. Then \(\mathbb QI=K\),
and \(I\) is a fractional ideal of its multiplier order
\(\mathcal O_I=\{a\in K:aI\subseteq I\}\). We fix a norm-one unit
\(\varepsilon>1\) with \(\varepsilon I=I\); such a unit always exists.

A basis \((\beta_1,\beta_2)\) of \(I\) is \emph{oriented} if
\(\beta_1\beta_2'-\beta_1'\beta_2>0\).
Choose such a basis with \(\beta_2\) totally positive, and put
\(\tau=\beta_1/\beta_2\). Write
$$
 \varepsilon(\beta_1,\beta_2)
 =(a\beta_1+b\beta_2,c\beta_1+d\beta_2),
 \qquad \gamma=\begin{pmatrix}a&b\\c&d\end{pmatrix}
 \in\mathrm{SL}_2(\mathbb Z).
$$
Then \(\gamma\tau=\tau\) and \(c\tau+d=\varepsilon\).

\begin{definition}
The finite quantum dilogarithm \(E_{I,\varepsilon}\) is a function on
$$
 G_{I,\varepsilon}
 =\{x\in K/I:(\varepsilon-1)x=0\}
 =(\varepsilon-1)^{-1}I/I.
$$
For \(x\in G_{I,\varepsilon}\), choose a representative in \(K\)
and write \((\varepsilon^{-1}-1)x=u\beta_1+v\beta_2\), with
\(u,v\in\mathbb Z\). We define
$$
 E_{I,\varepsilon}(x)=
 \begin{cases}
  \mu_\gamma\Phi_{\gamma,u,0}(x/\beta_2;\tau),&x\ne0,\\
  \sqrt\varepsilon,&x=0.
\end{cases}
$$
Here \(\Phi_{\gamma,u,0}\) is the modular quantum dilogarithm
with definition as in~\cite[Section~2.2]{RW26}, and
\(\mu_\gamma=\mu_{I,\varepsilon}\) is the Dedekind eta multiplier.
\end{definition}

The group has order \(N=\operatorname{Tr}(\varepsilon)-2\), since
\(\operatorname{Nm}(\varepsilon-1)=2-\operatorname{Tr}(\varepsilon)\).
In Appendix~\ref{sec:mixed-homothety}, we verify that
\(E_{I,\varepsilon}(x)\) is independent of the representative and of the oriented basis
with totally positive second vector.

For \(c\in K_+\), we may use the basis \((c\beta_1,c\beta_2)\)
on \(cI\). The matrix and the normalized arguments are unchanged, so
\begin{equation}\label{eq:homothety}
 E_{cI,\varepsilon}(cx)=E_{I,\varepsilon}(x).
\end{equation}

We next define the Gaussian and bicharacter used in the functional
equations. Let \(\omega_I:I\times I\to\mathbb Z\) be the alternating form with
\(\omega_I(\beta_1,\beta_2)=1\) for an oriented basis. We use the
same notation for its \(\mathbb Q\)-bilinear extension to \(K\times K\).
We also define $s_I\colon I\to \{\pm1\}$ by
$$
 s_I(t)=\begin{cases}1,&t\in2I,\\-1,&t\notin2I.\end{cases}
$$
Following the notation of~\cite{RW26}, write
\(\mathbf e(z)=\exp(2\pi iz)\), and define
\begin{equation}\label{eq:gaussianideal}
 \ang{x}=\ang{x}_{I,\varepsilon}
 =s_I((\varepsilon-1)x)\,
   \ee\left(\frac12\omega_I(x,\varepsilon x)\right).
\end{equation}
This is the formula in~\cite[Equation~(3)]{RW26}, written without
coordinates. Using
\(s_I(x+y)s_I(x)s_I(y)=(-1)^{\omega_I(x,y)}\) for \(x,y\in I\),
we see that $\ang{x}_{I,\eps}$ is independent of the representative of \(x\in G_{I,\varepsilon}\).
We have \(\ang{-x}=\ang{x}\), and the associated bicharacter is
\begin{equation}\label{eq:pairingideal}
 \ang{x;y}=\frac{\ang{x+y}}{\ang{x}\ang{y}}
 =\ee\bigl(\omega_I(x-\varepsilon x,y)\bigr).
\end{equation}
To check nondegeneracy, note that
\(\omega_I(x-\varepsilon x,y)=\omega_I(\varepsilon x,(\varepsilon-1)y)\).
As \(y\) runs through \((\varepsilon-1)^{-1}I\), the second
argument on the right runs through \(I\). Since $\omega_I$ is unimodular on \(I\), if $\ang{x;\cdot}$ is a trivial character, we must have \(\varepsilon x\in I\), and hence \(x\in I\). Thus we obtain a metric group in the sense
of~\cite[Section~4.1]{RW26}.

On \(G=G_{I,\varepsilon}\), we use the normalized Fourier transform
$$
 \widehat f(y)=\frac1{\sqrt{|G|}}\sum_{x\in G}f(x)\ang{x;-y}.
$$
Write \(\delta(x)=1\) if \(x=0\), and \(\delta(x)=0\) otherwise.
We recall the functional equations
from~\cite[Theorems~1--2, Proposition~10]{RW26}.
\begin{proposition} \label{prop:fqdfeqs}
    Let \(E=E_{I,\eps}\) and \(G=G_{I,\eps}\) be as above, with \(|G|=N\). The values of \(E\) are algebraic and satisfy
    \begin{align}
    E(x)E(-x) &= \ang{x}^{-1} + \sqrt{N}E(0)\delta(x)\,, \label{eq:reflection} \\
    \widehat{E}(x) &= \lambda\ang{x}E(x)\,. \label{eq:fourier}
    \end{align}
    Here \(\lambda=\mu_\gamma\) is a twenty-fourth root of unity,
    and \(\lambda^3=N^{-1/2}\sum_{t\in G}\ang{t}^{-1}\).
\end{proposition}
We will also use the product form of the pentagon relation
from~\cite[Equation~(36)]{RW26}:
    \begin{equation} \label{eq:pentagonproduct}
    \frac{1}{\sqrt{N}}\sum_{t\in G}E(t)\ang{t}E(x-t)\ang{t;y} =
	\ang{x+y}E(-x-y)E(x)E(y) - NE(0)\delta(x)\delta(y)\,.
    \end{equation}
For conjugation and powers of the period, we use
\cite[Corollary~1 and Proposition~8]{RW26}. We view all groups
\(G_{I,\eps^r}\) as subgroups of \(K/I\); in particular,
\(G_{I,\eps}\subseteq G_{I,\eps^r}\).
\begin{proposition} \label{prop:powerconj}
    Let \((I,\eps)\) be as above. Then for all \(r\ge1\) we have
    \begin{align}
    \ol{E_{I,\eps}(x)} &= E_{I,\eps}(x)\ang{x}\,, \qquad\quad\;\; x\in G_{I,\eps}\,,
    \label{eq:conjugation}\\
    E_{I,\eps^r}(x) &= E_{I,\eps}(x)^r\,, \qquad\qquad\;\, x\in G_{I,\eps}\,,
    \label{eq:power}\\
    E_{I,\eps^r}(x) &= E_{I,\eps^r}(\eps x)\,, \qquad\qquad x\in G_{I,\eps^r}
    \label{eq:epsinvariance}\,.
    \end{align}
\end{proposition}

Here by $\ol{z}$ we denote the complex conjugate of~$z$.
When $I$ or $\eps$ is fixed, we often omit the corresponding subscript in~$E$.
We will often make use of the identity $\sqrt N=E(0)-E(0)^{-1}$.

The key observation is that distribution relations connect the values
of~$E_{I,\eps}$ across different pseudolattices~$I$. Note that for a pair of pseudolattices $I\subseteq J$ we have a canonical projection $\pi \colon K/I\to K/J$ with finite kernel~$J/I$.
\begin{proposition} \label{prop:distribution}
    \begin{thmenum}
    \item Let $I\subseteq J$ be a pair of pseudolattices stabilized by $\eps$ and set $d=|J/I|$. Then for any $x\in G_{J,\eps}$ we have
    \begin{equation} \label{eq:distribution1}
    \frac{\mu_{I,\eps}^d}{\mu_{J,\eps}}E_{J,\eps}(x) = \prod_{y}E_{I,\eps^{r_y}}(y)\,,
    \end{equation}
    where the product is over representatives~$y$ of $\eps$-orbits in $\pi^{-1}(x)$, one per orbit, and $r_y$ is the least positive integer such that~$\eps^{r_y}y=y$ in $K/I$.
    \item Let~$I$ be a pseudolattice stabilized by~$\eps$ and let $H$ be a subgroup of $G_{I,\eps}$. Define $J=\{z\in K\colon z+I\in H\}$. Then~$I\subseteq J\subseteq \frac{1}{\eps-1}I$, $H=J/I$, $J$ is stabilized by~$\eps$, and for any $x\in G_{I,\eps}$ we have
    \begin{equation} \label{eq:distribution2}
    \frac{\mu_{I,\eps}^{|H|}}{\mu_{J,\eps}}E_{J,\eps}(\pi(x)) = \prod_{u\in H}E_{I,\eps}(x+u)\,.
    \end{equation}
    \end{thmenum}
\end{proposition}
We prove this in Appendix~\ref{sec:orbit-distribution}.
Note that dividing~\eqref{eq:distribution2} by its specialization at $x=0$ gives
    \begin{equation} \label{eq:distribution2norm}
    \frac{E_{J,\eps}(\pi(x))}{E_{J,\eps}(0)} = \prod_{u\in H}\frac{E_{I,\eps}(x+u)}{E_{I,\eps}(u)}\,.
    \end{equation}

\section{Local valuation estimates}
\label{sec:local-cyclic}
Fix an odd prime \(p\) and a valuation \(v\) of \(\overline\QQ\),
normalized by \(v(p)=1\). Let \(\mathfrak m\) and \(k\) be the maximal ideal and residue field of the valuation ring of \(v\). Throughout this section,
integrality and congruences are with respect to \(v\). 
We will use Fourier integrality
to control reduction on cosets of subgroups of order \(p\) and \(p^2\).
In the following lemma, we prove the three properties needed below,
using the integral \(q\)-Pascal calculation for Fourier matrices
from~\cite[Lemma 3.5 and Corollary 3.12]{KW04}.
We will denote the function sending $x\mapsto f(x)^{-1}$ simply by $f^{-1}$ when there should be no confusion.

\begin{lemma}\label{lem:unified-fourier-lattice}
\label{cor:unified-cyclic-support}
Let \(G\) be a finite abelian group with a nondegenerate bicharacter $\ang{\cdot;\cdot}$,
and suppose its \(p\)-primary subgroup is
\(H=(\mathbb Z/p^s\mathbb Z)^d\), where \(s\ge1\) and
\(d\in\{1,2\}\). Let \(f:G\to\overline\QQ\) and its normalized
Fourier transform 
    \[\widehat{f}(y) = \frac{1}{\sqrt{|G|}}\sum_{x\in G}f(x)\ang{x;-y}\]
be integral, meaning that $v(f(x))\ge0$ and $v(\widehat{f}(y))\ge0$ for all $x,y\in G$.
\begin{thmenum}
\item If \(d=1\), the reduction of \(f\) on each
\(H[p]\)-coset is either zero everywhere or nonzero at more than
half the points.
\item Suppose \(d=1\), all values of~\(f\) are units at $v$, and
\(\widehat{f^{-1}}\) is integral at $v$. Then \(f\) is constant modulo
\(\fm\) on each \(H[p]\)-coset.
\item Suppose \(d=2\), all values of~\(f\) are units at $v$, and
\(\widehat{f^{-1}}\) is integral at $v$. If, on an \(H[p]\)-coset, the
reduction of~\(f\) modulo $\fm$ has the form \(A(u_1)B(u_2)\) in affine
coordinates, then at least one of \(A,B\) is constant.
\end{thmenum}
\end{lemma}
\begin{proof}
Write \(G=H\oplus C\), where \(|C|\) and \(p\) are coprime.
The two subgroups are orthogonal, since a value of the bicharacter
on \(H\times C\) has order dividing both a power of \(p\) and
\(|C|\). For \(c\in C\), put \(f_c(h)=f(h+c)\) on~\(H\).
Character orthogonality on \(C\) gives
$$
\widehat{f_c}(a)
 =\frac1{\sqrt{|C|}}\sum_{b\in C}\ang{c;b}\widehat f(a+b),
 \qquad a\in H.
$$
Indeed, after expanding \(\widehat f\), the sum over \(b\) is
\(\sum_{b\in C}\ang{c-c';b}=|C|\delta(c-c')\).
The coefficients in this identity are units at \(v\), so
\(\widehat{f_c}\) is integral. The same argument applies to
\(f^{-1}\) in parts \emph{(ii)} and \emph{(iii)}.
It therefore suffices to work on \(H\).
For $d=1,2$ write $x=(x_1,\dots,x_d)\in H$, using integer representatives \(0\le x_i<p^s\) for the coordinates.
Choose a primitive \(p^s\)-th root \(\zeta\) and change frequency coordinates
so that the Fourier kernel on~$H$ is \(\zeta^{-x\cdot y}\).

We will show that, on each \(H[p]\)-coset, the sum of the reduction
of \(f\) against every polynomial of total degree less than
\(d(p-1)/2\) is zero in \(k\). We first obtain a congruence on
\(H\) using the Gaussian binomial coefficients
$$
\begin{bmatrix}i\\j\end{bmatrix}_{\!\zeta}
= \frac{(\zeta;\zeta)_i}{(\zeta;\zeta)_j(\zeta;\zeta)_{i-j}}=\frac{(\zeta^i;\zeta^{-1})_j}{(\zeta;\zeta)_j},
 \qquad 0\le i,j<p^s,
$$
where \((t;q)_j=\prod_{r=0}^{j-1}(1-q^rt)\).
These coefficients are integral and reduce to \(\binom ij\), since
\(\zeta\equiv1\pmod{\mathfrak m}\) and
\[\begin{bmatrix}i+1\\j\end{bmatrix}_q
=\begin{bmatrix}i\\j-1\end{bmatrix}_q
+q^j\begin{bmatrix}i\\j\end{bmatrix}_q\,.\]
Note that the coefficients vanish when \(i<j\).

Fix \(j_i\), with \(0\le j_i<p^s\), and expand
$$
\prod_{i=1}^d(X_i;\zeta^{-1})_{j_i}
 =\sum_a c_aX_1^{a_1}\cdots X_d^{a_d},
 \qquad c_a\in\ZZ[\zeta],
$$
where \(0\le a_\nu\le j_\nu\). The coefficients \(c_a\) are
integral at \(v\). Substituting \(X_\nu=\zeta^{x_\nu}\),
multiplying by \(f(x)\), and summing over \(x\in H\), we obtain
$$
\left(\prod_{\nu=1}^d(\zeta;\zeta)_{j_\nu}\right)
 \sum_{x\in H}f(x)
 \prod_{i=1}^d
 \begin{bmatrix}x_i\\j_i\end{bmatrix}_{\!\zeta}
 =\sum_a c_a\sum_{x\in H}f(x)\zeta^{a\cdot x}
 =\sqrt{|H|}\sum_a c_a\widehat f(-a).
$$
Each \(\widehat f(-a)\) is integral by hypothesis, so the
right-hand side has valuation at least \(ds/2\). The factors
\((\zeta;\zeta)_{j_i}\) are nonzero, and hence
\begin{equation} \label{eq:valuationbound}
v\left(\sum_{x\in H}f(x)
 \prod_{i=1}^d
 \begin{bmatrix}x_i\\j_i\end{bmatrix}_{\!\zeta}\right)
 \ge\frac{ds}{2}
       -\sum_{i=1}^d v((\zeta;\zeta)_{j_i}).    
\end{equation}
The valuations \(v((\zeta;\zeta)_j)\) strictly increase with \(j\), since every factor $(1-\zeta^r)$ has a positive valuation. Moreover
\[
\sum_{r=1}^{p^s-1}v(1-\zeta^r)=s,\qquad v(1-\zeta^r)=v(1-\zeta^{p^s-r}).
\]
Pairing the factors therefore gives
$$
v((\zeta;\zeta)_j)+v((\zeta;\zeta)_{p^s-1-j})=s.
$$
For \(d=1\), the lower bound in~\eqref{eq:valuationbound} is positive when
\(j_1<(p^s-1)/2\). For \(d=2\), it is positive when
\(j_2<p^s-1-j_1\), by the same identity and strict monotonicity.
Reducing the Gaussian binomial coefficients therefore gives
$$
\sum_{x\in H} f(x)\prod_{i=1}^d\binom{x_i}{j_i}
 \equiv0\pmod{\mathfrak m}
 \qquad\text{when}\qquad\sum_{i=1}^d j_i<\frac{d(p^s-1)}{2}\,.
$$

We now separate the cosets of \(H[p]\). Write \(x_i=b_i+p^{s-1}u_i\) and \(j_i=c_i+p^{s-1}r_i\),
where \(0\le b_i,c_i<p^{s-1}\) and \(0\le u_i,r_i<p\).
The vector \(b\) specifies the $H[p]$-coset; for a fixed $b$, the vector \(u\in \mathbb F_p^d\) gives coordinates for that coset. Fix \(r\) with
\(\sum r_i<d(p-1)/2\). Since \(d\in\{1,2\}\) and the \(r_i\) are integers, even the
largest choices \(c_i=p^{s-1}-1\) give
$$
\sum_{i=1}^d j_i
 \le d(p^{s-1}-1)+p^{s-1}\left(\frac{d(p-1)}2-1\right)
 <\frac{d(p^s-1)}2.
$$
Thus the preceding congruence applies for every choice of \(c\). In characteristic \(p\), we have
\((1+T)^{b+p^{s-1}u}=(1+T)^b(1+T^{p^{s-1}})^u\), so we have partial Lucas congruences
$$
\binom{b+p^{s-1}u}{c+p^{s-1}r}\equiv\binom bc\binom ur\pmod p.
$$
For every \(c\), the preceding congruence therefore reads
$$
\sum_{0\le b_1,\ldots,b_d<p^{s-1}}
 \left(\prod_{i=1}^d\binom{b_i}{c_i}\right)
 \left(\sum_{u\in\mathbb F_p^d}f(b+p^{s-1}u)
       \prod_{i=1}^d\binom{u_i}{r_i}\right)
 \equiv0\pmod{\mathfrak m}.
$$
Treating this as a linear system in the inner sums,
the associated matrix is a
tensor product of triangular Pascal matrices
\((\binom bc)_{0\le b,c<p^{s-1}}\), each with diagonal one. Inverting
this matrix modulo \(\mathfrak m\), we find that every inner sum
belongs to \(\mathfrak m\). Finally, \(\binom{u_i}{r_i}\) has $u$-degree
\(r_i\) and leading coefficient \(1/r_i!\), which is nonzero
because \(r_i<p\). An invertible triangular change of basis
therefore replaces these weights by monomials, giving
\begin{equation} \label{eq:momentvanish}
\sum_{u\in\mathbb F_p^d}f(b+p^{s-1}u)
 \prod_{i=1}^d u_i^{r_i}
 \equiv0\pmod{\mathfrak m}
 \qquad\text{when}\qquad\sum r_i<\frac{d(p-1)}2.
\end{equation}
By linearity, the reduction of \(f\) on each coset has zero sum in
\(k\) against every polynomial over \(k\) of total degree less than
\(d(p-1)/2\). An affine change of coordinates preserves this degree
bound, so the assertion holds in any affine coordinates on the coset.

To deduce the three assertions, represent each one-variable residue
function by its polynomial of degree at most \(p-1\). If such a
polynomial \(A\) is nonzero, then
$$
\sum_{t\in\mathbb F_p}t^{p-1-\deg A}A(t)
 =-\operatorname{lc}(A),
$$
where \(\operatorname{lc}(A)\) is its leading coefficient.
For \(d=1\), let \(A\)
represent the reduction of \(f\) on a coset. If
\(\deg A>(p-1)/2\), the monomial \(t^{p-1-\deg A}\) has degree
less than \((p-1)/2\), contradicting
\eqref{eq:momentvanish}. Therefore, \(\deg A\le (p-1)/2\).
A nonzero polynomial of this degree has fewer than \(p/2\) roots,
which proves~(i). Under the additional assumptions of~(ii), the representatives of \(f\) and \(f^{-1}\) both have
this degree bound. Their product minus one has degree at most \(p-1\)
and vanishes at all \(p\) points; it is therefore identically zero,
so both representatives are constant.

For \(d=2\), apply the same test in both variables. If
\(\deg A+\deg B>p-1\), the monomial $u_1^{p-1-\deg A}u_2^{p-1-\deg B}$ has
total degree less than \(p-1\), but its sum against \(A(u_1)B(u_2)\)
is nonzero, a contradiction. Applying this also to the reciprocal gives
$$
\deg A+\deg B\le p-1,\qquad
\deg A^{-1}+\deg B^{-1}\le p-1.
$$
Here \(A^{-1}\) denotes the polynomial representing the reciprocal
function. A nonconstant \(A\) satisfies
\(\deg A+\deg A^{-1}\ge p\), since otherwise their product
would be identically one as a polynomial. The same holds for \(B\),
so both cannot be nonconstant. This proves~(iii).
\end{proof}

We now apply the lemma to a finite quantum dilogarithm $E\colon G\to\ol{\QQ}$.
By reflection, all its values are nonzero and
\(v(E(-t))=-v(E(t))\); here \(E(0)=\sqrt\eps\) is a unit.
For \(x\ne0\), write
$$
R_x(t)=\frac{E(x+t)}{E(t)}.
$$
Reflection gives
\(R_x(t)=\ang{t}E(x+t)E(-t)-\sqrt N E(x)\delta(t)\).
Taking its Fourier transform, reversing the summation variable, and
using the $5$-term equation~\eqref{eq:pentagonproduct}, we obtain
\(\widehat{R_x}(t)+E(x)=\ang{x+t}E(-x-t)E(x)E(t)\).
Applying reflection once more, with the exceptional term at \(t=-x\),
gives
\begin{equation}\label{eq:translation-ratio}
\widehat{R_x}(t)
 =E(x)\bigl(R_x(t)^{-1}-1\bigr)
  +\sqrt N\ang{x}^{-1}\delta(t+x).
\end{equation}
Taking the Fourier transform of this identity gives
$$
\widehat{E(x)/R_x}(t)
 =R_x(-t)+E(x)\sqrt N\delta(t)-\ang{x}^{-1}\ang{x;t}.
$$

\begin{theorem}[Cyclic translation]\label{thm:local-cyclic-translation}
Suppose the \(p\)-primary subgroup of \(G\) is nontrivial and cyclic.
Then for every \(h\in G\) of order \(p\), all the ratios \(R_h(t)\)
are units at \(v\), and
$$
R_h(t)\equiv1\pmod{\mathfrak m}\qquad(t\in G).
$$
In particular, \(v(E(h))=0\).
\end{theorem}
\begin{proof}
Let \(U=G[p]\), and put \(w(t)=v(E(t))\). We first show that
\(w\) is constant on each \(U\)-coset. If not, let \(D>0\) be the
largest difference between two values of \(w\) on a common
\(U\)-coset, and choose \(0\ne h\in U\) for which
\(\max_t v(R_h(t))=D\).
Since \(w(-h)=-w(h)\), we have \(2|w(h)|\le D\).
Choose an algebraic number \(z\) with
$$
v(z)=\max\left\{-\min_t v(R_h(t)),\ D-w(h)\right\}.
$$
Then \(zR_h\) and \(zE(h)/R_h\) are integral, and at least one
of these two functions takes a unit value. The bound on \(w(h)\) gives
\(v(z)\ge D-w(h)\ge D/2>0\), and \(v(zE(h))\ge D\).
The two Fourier identities give
$$
\begin{aligned}
\widehat{zR_h}(t)
 &=\frac{zE(h)}{R_h(t)}-zE(h)
       +z\sqrt N\ang{h}^{-1}\delta(t+h),\\
\widehat{zE(h)/R_h}(t)
 &=zR_h(-t)+zE(h)\sqrt N\delta(t)
       -z\ang{h}^{-1}\ang{h;t}.
\end{aligned}
$$
Every term is integral, so we can apply part~(i) of Lemma~\ref{cor:unified-cyclic-support} to both scaled functions.

If \(zE(h)/R_h\) takes a unit value, then \(v(zE(h))=D\),
and the unit values occur exactly at the points of
$$
 S=\{t\in G:v(R_h(t))=D\}.
$$
By part~(i) of Lemma~\ref{cor:unified-cyclic-support}, some \(U\)-coset \(C\)
satisfies \(|S\cap C|>p/2\). Hence \(S\cap C\) contains
two points \(t,t+h\), giving
$$
 w(t+2h)-w(t)=v(R_h(t+h))+v(R_h(t))=2D,
$$
a contradiction. Otherwise \(zR_h\) takes a unit value and
\(v(z)>D-w(h)\ge D/2\). Applying the same argument at the points
where \(v(R_h)=-v(z)\), we find consecutive points with
\(w(t)-w(t+2h)=2v(z)>D\), again a contradiction.
Thus \(w\) is constant on \(U\)-cosets, and in particular
\(w(h)=w(0)=0\).

Now \(R_h\) and its reciprocal are units with integral Fourier
transforms, so by Lemma~\ref{lem:unified-fourier-lattice}\emph{(ii)}
their reductions modulo $\fm$ are constant on each \(U\)-coset. For each \(t\in G\), we have
$$
 \prod_{j=0}^{p-1}R_h(t+jh)
 =\frac{E(t+ph)}{E(t)}=1.
$$
Thus the common residue \(\rho\) on this coset satisfies
\(\rho^p=1\), and hence \(\rho=1\) in characteristic \(p\).
\end{proof}

\section{Algebraic units}
\label{sec:global-units}
Fix \(\eps>1\), and consider all \(\eps\)-stable pseudolattices~$I$. Put
\(N=\operatorname{Tr}(\eps)-2\).
Fix an odd prime \(p\) and a valuation \(v\mid p\). For each lattice,
regard \(w_I(x)=v(E_{I,\eps}(x))\) as a real-valued function and
take its ordinary complex Fourier coefficients
$$
\widehat w_I(\theta)=\frac1{\sqrt N}
  \sum_{x\in G_{I,\eps}}w_I(x)\theta(x)^{-1}.
$$
We will show that all the coefficients $\widehat w_I(\theta)$ vanish. 
Using the distribution relation, we write each coefficient as an average of coefficients on larger lattices. A nonzero coefficient of largest absolute value must then
remain unchanged along these inclusions. We will choose the lattices so that
Theorem~\ref{thm:local-cyclic-translation} forces the
last coefficient to be zero.

There are only finitely many coefficients \(\widehat w_I(\theta)\)
to consider. Indeed, choose a positive integer \(c\) with
\(c\mathcal O_K\subseteq\mathbb Z[\eps]\). Then
\(c\mathcal O_KI\subseteq I\subseteq\mathcal O_KI\). Up to totally
positive homothety, the fractional ideal \(\mathcal O_KI\) has only
finitely many possibilities, by finiteness of the narrow ideal class
group. For each choice, there are only finitely many intermediate lattices
between \(c\mathcal O_KI\) and \(\mathcal O_KI\). Thus there are only finitely 
many \(\varepsilon\)-stable pseudolattices up to totally positive homothety. 
Since \(E\) is unchanged under these homotheties, only finitely many 
valuations and Fourier coefficients occur.

\begin{lemma}\label{lem:fourier-averaging}
Suppose \(I\subseteq J\) and \((\eps-1)J\subseteq I\). Let
\(\phi:G_{I,\eps}\to G_{J,\eps}\) be the natural map, and put
\(D=[J:I]\). Then for every character \(\theta\) of $G_{I,\eps}$ that is trivial on \(J/I\),
$$
\widehat w_I(\theta)=\frac1D\sum_{\theta'\circ\phi=\theta}\widehat w_J(\theta').
$$
\end{lemma}
\begin{proof}
The map \(\phi\) has kernel \(J/I\), and
\(\phi(G_{I,\varepsilon})\) has index \(D\) in
\(G_{J,\varepsilon}\). Thus \(\theta\) descends to a
character of \(\phi(G_{I,\varepsilon})\). The descended character
has exactly \(D\) extensions to \(G_{J,\varepsilon}\), namely
the characters \(\theta'\) satisfying
\(\theta'\circ\phi=\theta\).
Taking valuations in~\eqref{eq:distribution2}, whose eta
factors are units, gives
$$
w_J(\phi(x))=\sum_{h\in J/I}w_I(x+h).
$$
Character orthogonality gives, for every \(y\in G_{J,\varepsilon}\),
$$
 \sum_{\theta'\circ\phi=\theta}\theta'(y)^{-1}
 =\sum_{\substack{x\in G_{I,\varepsilon}\\\phi(x)=y}}
        \theta(x)^{-1}.
$$
Indeed, both sides vanish outside the image of \(\phi\); if
\(y=\phi(x)\), both equal \(D\theta(x)^{-1}\), since
each fibre has \(D\) points and \(\theta\) is trivial on
\(\ker\phi\). Consequently, the distribution identity gives
$$
 \begin{aligned}
 \sum_{\theta'\circ\phi=\theta}\widehat w_J(\theta')
 &=\frac1{\sqrt N}\sum_{x\in G_{I,\varepsilon}}
           w_J(\phi(x))\theta(x)^{-1}\\
 &=\frac1{\sqrt N}\sum_{h\in J/I}
           \sum_{x\in G_{I,\varepsilon}}
           w_I(x+h)\theta(x)^{-1}\\
 &=D\widehat w_I(\theta).
 \end{aligned}
$$
The last equality uses \(\theta(h)=1\) for \(h\in J/I\).
Dividing by \(D\) proves the formula.
\end{proof}

\begin{lemma}\label{lem:cyclic-path}
Suppose \(p\mid N\). For every character $\theta$ of $G_{I,\eps}$ there exist a finite chain
\(I=I_0\subseteq I_1\subseteq\cdots\subseteq I_r\)
of inclusions as in Lemma~\ref{lem:fourier-averaging}
and characters \(\theta_i\) of \(G_{I_i,\eps}\), with
\(\theta_0=\theta\), such that
$$
 \theta_{i+1}\circ\phi_i=\theta_i,
 \qquad
 \phi_i:G_{I_i,\eps}\longrightarrow G_{I_{i+1},\eps},
$$
where \(\phi_i\) is the natural map. The final group
\(G_{I_r,\eps}[p^\infty]\) is cyclic, and \(\theta_r\)
is faithful on it.
\end{lemma}
\begin{proof}
Let \(M=I^\vee=\{a\in K:\operatorname{Tr}(aI)\subseteq\mathbb Z\}\)
be the trace dual. Under the trace pairing,
\(a\in M\) represents the character \(x\mapsto\ee(\operatorname{Tr}(ax))\),
identifying \(\widehat G_{I,\eps}\) with \(M/(\eps-1)M\). Choose a nonzero
representative \(a\in M\) of the given character; for the trivial
character, take any nonzero \(a\in(\eps-1)M\).
We define
$$
M_i=a\mathbb Z[\eps]+(\eps-1)^iM,\qquad I_i=M_i^\vee.
$$
These are $\eps$-stable pseudolattices, and
\(M_{i+1}\subseteq M_i\), \((\eps-1)M_i\subseteq M_{i+1}\). Dualizing gives
$$
I=I_0\subseteq I_1\subseteq\cdots,\qquad (\eps-1)I_{i+1}\subseteq I_i.
$$
At each step take the character $\theta_i$ represented by \(a\). These characters satisfy $\theta_{i+1}\circ\phi_i=\theta_i$, and since \(a\in M_{i+1}\), the character on
\(G_{I_i,\eps}\) is trivial on \(I_{i+1}/I_i\).

The group \(M/a\mathbb Z[\eps]\) is finite. Since
\((\eps-1)^2=N\eps\) and \(\eps M=M\), we have
$$
 M_{2j}/a\mathbb Z[\eps]
   =N^j\bigl(M/a\mathbb Z[\eps]\bigr).
$$
As \(p\mid N\), multiplication by \(N^j\) kills the
\(p\)-primary component of this finite group for all sufficiently
large \(j\). Thus \([M_{2j}:a\mathbb Z[\eps]]\) is prime to
\(p\). Put \(q=[M_{2j}:a\mathbb Z[\varepsilon]]\), so \(p\nmid q\).
Inclusion and multiplication by \(q\) induce maps
$$
 \frac{a\mathbb Z[\varepsilon]}{(\varepsilon-1)a\mathbb Z[\varepsilon]}
 \mathrel{\mathop{\rightleftarrows}^{\iota}_{q}}
 \frac{M_{2j}}{(\varepsilon-1)M_{2j}}.
$$
Both compositions are multiplication by \(q\), which is invertible
on a finite \(p\)-group. Hence \(\iota\) induces an isomorphism
on the \(p\)-primary components. In the basis \(a,(\eps-1)a\), the relation
\((\eps-1)^2=N\eps\) gives
$$
 \frac{a\mathbb Z[\eps]}{(\eps-1)a\mathbb Z[\eps]}
   \simeq\mathbb Z/N\mathbb Z,
$$
generated by the image of \(a\). Its \(p\)-primary component is
therefore cyclic, and the character represented by \(a\) restricts
to a generator of the character group of
\(G_{I_{2j},\eps}[p^\infty]\). This proves both cyclicity and faithfulness.
\end{proof}

\begin{theorem}\label{thm:odd-prime-units}\label{cor:algebraic-units}
Every value \(E_{I,\eps}(x)\) is an algebraic unit.
\end{theorem}
\begin{proof}
By~\cite[Theorems~1 and~11]{RW26}, these values are algebraic and are units
at every place above two. It remains to prove that their valuations
vanish at every odd finite place.

First suppose \(p\mid N\). Keep \(\eps\) and \(v\) fixed and
choose one representative of each totally positive homothety class of
\(\eps\)-stable lattices. Among the characters on these finitely many
lattices, choose a coefficient \(\widehat w_I(\theta)\) having the largest
absolute value. By homothety invariance, its absolute value bounds
all coefficients on every \(\eps\)-stable lattice. Put \(A=\widehat w_I(\theta)\).
Let \((I_0,\theta_0),\ldots,(I_r,\theta_r)\) be the lattices and
compatible characters supplied by Lemma~\ref{lem:cyclic-path}, starting
with \((I_0,\theta_0)=(I,\theta)\). Put
$$
 A_i=\widehat w_{I_i}(\theta_i).
$$
We prove \(A_i=A\) by induction, starting from \(A_0=A\).
Let
\(\phi_i:G_{I_i,\eps}\to G_{I_{i+1},\eps}\)
be the natural map, and put
$$
 \mathcal X_i=
 \{\chi\in\widehat{G_{I_{i+1},\eps}}:
                  \chi\circ\phi_i=\theta_i\},
 \qquad D_i=[I_{i+1}:I_i].
$$
Thus \(\mathcal X_i\) consists of the \(D_i\) characters
on the next group compatible with \(\theta_i\), including
\(\theta_{i+1}\). If \(A_i=A\), we find that Lemma~\ref{lem:fourier-averaging} gives
$$
 A=\frac1{D_i}\sum_{\chi\in\mathcal X_i}
                   \widehat w_{I_{i+1}}(\chi).
$$
By maximality, every summand has absolute value at most \(|A|\).
If \(A=0\), every summand is therefore zero. If \(A\ne0\),
equality in the triangle inequality forces every summand to have modulus
\(|A|\) and the same argument as \(A\). Thus, in both cases,
\(\widehat w_{I_{i+1}}(\chi)=A\) for every
\(\chi\in\mathcal X_i\).
Taking \(\chi=\theta_{i+1}\) gives \(A_{i+1}=A\), completing the induction.
On the other hand, \(G_{I_r,\eps}[p^\infty]\) is cyclic and
\(\theta_r\) is faithful on it. If \(U\) is its subgroup of order
\(p\), Theorem~\ref{thm:local-cyclic-translation} says that \(w_{I_r}\)
is constant on \(U\)-cosets, whereas \(\theta_r|_U\) is nontrivial.
Summing over these cosets in the Fourier transform gives \(A_r=0\),
and thus $A=0$.
Maximality then forces all Fourier
coefficients to vanish, and Fourier inversion gives \(w_J=0\) for
every \(\eps\)-stable lattice \(J\).

For $p\nmid N$, choose \(r\ge1\) with
\(\eps^r\equiv1\pmod{p\mathcal O_K}\). Since
\(p\mid\operatorname{Tr}(\eps^r)-2\), we can apply the case just
proved for \(\eps^r\). For \(x\in G_{I,\eps}\),
\eqref{eq:power} gives
$$
0=v(E_{I,\eps^r}(x))=r\,v(E_{I,\eps}(x)),
$$
concluding the proof.
\end{proof}

\section{Frobenius at inert primes}
\label{sec:inert-frobenius}
Fix an odd prime \(p\) inert in \(K\), and a valuation above it.
We denote by \(\mathfrak m\) and \(k\) the maximal ideal and
residue field throughout this section. Note that we will now use the fact that all values of \(E\) are units, which is the content of Theorem~\ref{thm:odd-prime-units}.

In this and the following sections, we use the standard notation
$$
 \mathbb Z_{(p)}=\{a/b\in\mathbb Q:p\nmid b\},\qquad
 I_{(p)}=\{x/b:x\in I,\ b\in\mathbb Z,\ p\nmid b\}.
$$
If \(I\subseteq J\) are lattices, the natural map identifies
$$
 (J/I)[p^\infty]\simeq J_{(p)}/I_{(p)}.
$$
Indeed, allowing these denominators kills the other primary
components and leaves the \(p\)-primary component unchanged.
In particular, \(I_{(p)}=J_{(p)}\) if and only if
\([J:I]\) is prime to \(p\). For any period $\eps$ of $I$, multiplication by \(\eps-1\)
also identifies
$$
 G_{I,\eps}[p^\infty]
   \simeq I_{(p)}/(\eps-1)I_{(p)}.
$$
We call \(I\) \emph{locally maximal at \(p\)} if
\(p\nmid[\mathcal O_KI:I]\). Equivalently,
\(I_{(p)}=(\mathcal O_KI)_{(p)}\), so multiplication by
\(\mathcal O_K\) preserves \(I_{(p)}\).
We use the same denominator convention for orders and their ideals.
We first prove invariance under translations of
order \(p\). Passing to a larger lattice with cyclic \(p\)-primary group
lets us apply Theorem~\ref{thm:local-cyclic-translation}.
Proposition~\ref{prop:distribution}(ii) then transfers the
resulting congruences to products along cyclic summands.
Using the following lemma, we can then
recover invariance of the individual values from these products.

\begin{lemma}\label{lem:line-products}
Let \(H=(\mathbb Z/p^s\mathbb Z)^2\), with \(s\ge1\), and
\(U=H[p]\). Suppose \(g:H\to k^\times\) is a function such that for every cyclic direct summand \(L\subseteq H\) of order $p^s$ the product
\(\prod_{\ell\in L}g(x+\ell)\) is invariant under \(U\).
Then \(g\) itself is invariant under \(U\).
\end{lemma}
\begin{proof}
Write \([t]\) for the basis element of \(\mathbb Z[H]\)
corresponding to \(t\in H\). For \(a\in U\), we have
$$
([a]-[0])\sum_L\sum_{\ell\in L}[\ell]
 =p^s([a]-[0]).
$$
Here the sum is over all cyclic direct summands of \(H\) of order $p^s$. Let \(\chi\) be a complex character of \(H\) with
\(\chi(a)\ne1\). Since every character of order less than
\(p^s\) is trivial on \(H[p]\), the image of \(\chi\)
has order \(p^s\). Thus \(\ker\chi\) is a cyclic direct
summand of order \(p^s\). The sum of \(\chi\) over
\(\ker\chi\) is \(p^s\), whereas the sum over every other
cyclic direct summand is zero.
For a character trivial on \(a\), both sides evaluate to zero.
This proves the identity. Applying it multiplicatively to \(g\), we obtain
$$
1=\prod_L\prod_{\ell\in L}\frac{g(x+a+\ell)}{g(x+\ell)}
 =\left(\frac{g(x+a)}{g(x)}\right)^{p^s}.
$$
Since \(k^\times\) has no nontrivial \(p\)-power torsion, the
ratio is one, as required.
\end{proof}

\begin{lemma}\label{lem:inert-translation}
Suppose \(I\) is locally maximal at \(p\),
and \(\eta I=I\), with \(\eta>1\) totally positive and
\(\eta\equiv1\pmod{p\mathcal O_K}\). Then
$$
E_{I,\eta}(x+a)\equiv E_{I,\eta}(x)\pmod{\mathfrak m}
\qquad(x\in G_{I,\eta},\ a\in p^{-1}I/I).
$$
\end{lemma}
\begin{proof}
Write \(\eta-1=p^sB\), where \(s\ge1\),
\(B\in\mathcal O_K\), and \(B\notin p\mathcal O_K\).
Since \(p\) is inert, the image of \(B\) in
\(\mathcal O_K/p\mathcal O_K=\mathbb F_{p^2}\) is nonzero.
Expanding \(\operatorname{Nm}(1+p^sB)=1\), we obtain
\(\operatorname{Tr}(B)=-p^s\operatorname{Nm}(B)\).
The residue of \(B\) in \(\mathbb F_{p^2}\) is therefore
nonzero and has trace zero. Since \(p\) is odd, this residue
cannot lie in \(\mathbb F_p\).

The inclusion \(I\subseteq\mathcal O_KI\) induces an
isomorphism modulo \(p\), because its index is prime to \(p\).
Thus \(I/pI\) is a one-dimensional vector space over
\(\mathbb F_{p^2}\), and multiplication by \(B\) preserves
no \(\mathbb F_p\)-line. Moreover, \(B\) is a unit in
\((\mathcal O_K)_{(p)}\), so \(BI_{(p)}=I_{(p)}\).
It follows that the full \(p\)-primary subgroup of
\(G_{I,\eta}\) is \(H=p^{-s}I/I\).

For a cyclic direct summand \(L\subseteq H\) of order $p^s$, let \(J\)
be its inverse image in \(K\), so \(J/I=L\).
Then \((\eta-1)J\subseteq I\subseteq J\), and
\(\operatorname{Nm}(\eta)=1\) implies \(\eta J=J\).
Choose \(z\in I\) with \(L=\langle p^{-s}z\rangle\).
Since \(z\notin pI\), we may choose \(z_2\in I\) such that
their images form a basis of \(I/pI\). They then form a basis
of \(I_{(p)}\) over \(\mathbb Z_{(p)}\): the determinant
of the change-of-basis matrix is prime to \(p\).
Write \((B_{ij})\) for multiplication by \(B\) in this basis.
In the basis \(p^{-s}z,z_2\) of \(J_{(p)}\), multiplication
by \(\eta-1\) has matrix
$$
 \begin{pmatrix}
 p^sB_{11}&p^{2s}B_{12}\\
 B_{21}&p^sB_{22}
 \end{pmatrix}.
$$
The entry \(B_{21}\) is a unit in \(\mathbb Z_{(p)}\),
because multiplication by \(B\) does not preserve the line
through \(z\) modulo \(p\). This unit entry lets one relation
eliminate a generator from the cokernel of the matrix, leaving a
cyclic group. That cokernel
is
$$
 J_{(p)}/(\eta-1)J_{(p)}
 \cong G_{J,\eta}[p^\infty].
$$

For \(a\in H[p]\), its image in \(G_{J,\eta}\) has order at
most \(p\). Applying Theorem~\ref{thm:local-cyclic-translation} to
\(E_{J,\eta}\), and then using
Proposition~\ref{prop:distribution}(ii), we obtain

$$
\prod_{\ell\in L} E_{I,\eta}(x+a+\ell)
 \equiv\prod_{\ell\in L}E_{I,\eta}(x+\ell)\pmod{\mathfrak m}.
$$
We conclude by applying Lemma~\ref{lem:line-products} to the
reduction of \(E\) on each coset of \(H\).
\end{proof}

\begin{theorem}[Inert Frobenius]\label{thm:inert-frobenius}
For every odd prime \(p\) inert in \(K\), every valuation above
\(p\), and every \(x\in G_{I,\eps}\),
$$
E_{I,\eps}(px)\equiv E_{I,\eps}(x)^{p^2}\pmod{\mathfrak m}.
$$
\end{theorem}
\begin{proof}
First suppose \(I\) is locally maximal at \(p\). Let \(d\) be
the multiplicative order of \(\eps\) modulo \(p\); it divides \(p+1\), since $\varepsilon^p\equiv\varepsilon^{-1}$ for inert primes.
Every nonzero \(\eps\)-orbit in \(p^{-1}I/I\) has length \(d\).
For \(x\in G_{I,\eps}\), we divide the orbit distribution formula
for \(I\subseteq p^{-1}I\) by the same formula at zero. Using positive
homothety, we obtain
$$
\frac{E_{I,\eps}(px)}{E_{I,\eps}(0)}
=\frac{E_{I,\eps}(x)}{E_{I,\eps}(0)}
 \prod_{O\subseteq(p^{-1}I/I)\setminus\{0\}}
 \frac{E_{I,\eps^d}(x+h_O)}{E_{I,\eps^d}(h_O)},
$$
where the product is over \(\eps\)-orbits, with representatives
\(h_O\). Applying Lemma~\ref{lem:inert-translation} with \(\eta=\eps^d\) and
using \eqref{eq:power}, we obtain
$$
\frac{E_{I,\eps^d}(x+h_O)}{E_{I,\eps^d}(h_O)}
 \equiv\frac{E_{I,\eps^d}(x)}{E_{I,\eps^d}(0)}
 =\left(\frac{E_{I,\eps}(x)}{E_{I,\eps}(0)}\right)^d
 \pmod{\mathfrak m}.
$$
There are \((p^2-1)/d\) orbits, so
$$
\frac{E_{I,\eps}(px)}{E_{I,\eps}(0)}
 \equiv\left(\frac{E_{I,\eps}(x)}{E_{I,\eps}(0)}\right)^{p^2}
 \pmod{\mathfrak m}.
$$
Also
$$
E_{I,\eps}(0)^{p^2-1}
 =\eps^{(p^2-1)/2}\equiv1\pmod{\mathfrak m},
$$
since \(\eps^{p+1}\equiv1\) and \(p\) is odd. This proves the
stated formula in the locally maximal case.

To pass to arbitrary lattices, we first deduce invariance under every
\(p\)-primary translation on a locally maximal one. If
\(h\in G_{I,\eps}\) and \(p^ah=0\), repeated application of the
congruence gives
$$
E_{I,\eps}(z+h)^{p^{2a}}
 \equiv E_{I,\eps}(p^az)
 \equiv E_{I,\eps}(z)^{p^{2a}}\pmod{\mathfrak m},
$$
and the Frobenius is injective on the residue field.

For arbitrary \(I\), choose \(a\ge0\) such that \(p^a\)
annihilates the \(p\)-primary component of
\(\mathcal O_KI/I\), and put
$$
 J=I\cap p^a\mathcal O_KI.
$$
Both lattices in the intersection are \(\varepsilon\)-stable,
so \(J\) is also stable. Since \(p^aI\subseteq J\), the
quotient \(I/J\) is a \(p\)-group. On the other hand,
$$
 p^a\mathcal O_KI/J
   \simeq p^a(\mathcal O_KI/I)
$$
has order prime to \(p\), by the choice of \(a\).
As \(J\subseteq\mathcal O_KJ\subseteq p^a\mathcal O_KI\),
the index \([\mathcal O_KJ:J]\) is prime to \(p\) as well.
Thus \(J\) is locally maximal at \(p\). Put \(D=[I:J]\).

The map \(\pi\colon K/J\to K/I\) has kernel \(I/J\), a \(p\)-group, and
is therefore an isomorphism on prime-to-\(p\) torsion. For \(x \in G_{I,\eps}\), let \(y\in K/J\) be the unique prime-to-\(p\) lift of the
prime-to-\(p\) component of \(x\). Every lift of \(x\)
has prime-to-\(p\) component \(y\). Uniqueness and compatibility
with multiplication by \(\varepsilon\) give
\(\varepsilon y=y\), so \(y\in G_{J,\varepsilon}\).
If~\(z\) represents an orbit of length \(r\) in \(\pi^{-1}(x)\), then \(z-y\in G_{J,\varepsilon^r}[p^\infty]\). The invariance under \(p\)-primary translations proved above applies to \(J\) at every period. Applying it at \(\eps^r\) gives
$$
E_{J,\eps^r}(z)
 \equiv E_{J,\eps^r}(y)=E_{J,\eps}(y)^r\pmod{\mathfrak m}.
$$
The orbit lengths sum to \(D\). For the fibre over zero, the same
argument applies with \(y=0\). Dividing the two orbit distribution
formulas, we obtain
$$
\frac{E_{I,\eps}(x)}{E_{I,\eps}(0)}
 \equiv\left(\frac{E_{J,\eps}(y)}{E_{J,\eps}(0)}\right)^D
 \pmod{\mathfrak m}.
$$
The common prime-to-\(p\) component over \(px\) is \(py\).
Applying the congruence for \(J\), we obtain
$$
\begin{aligned}
\frac{E_{I,\eps}(px)}{E_{I,\eps}(0)}
 &\equiv\left(\frac{E_{J,\eps}(py)}{E_{J,\eps}(0)}\right)^D\\
 &\equiv\left(\frac{E_{J,\eps}(y)}{E_{J,\eps}(0)}\right)^{Dp^2}
 \equiv\left(\frac{E_{I,\eps}(x)}{E_{I,\eps}(0)}\right)^{p^2}
 \pmod{\mathfrak m}.
\end{aligned}
$$
Finally, we remove the normalization using
\(E_{I,\eps}(0)^{p^2-1}\equiv1\pmod{\mathfrak m}\), as above.
\end{proof}

\section{Translation invariance at split primes}
Let \(I\) be a pseudolattice with multiplier order
\(\mathcal O=\{a\in K:aI\subseteq I\}\), of conductor
\(c=[\mathcal O_K:\mathcal O]\). Fix an odd split prime \(p\nmid c\)
and a valuation above it, again writing \(\mathfrak m\) and \(k\)
for its maximal ideal and residue field. Write
\(p\mathcal O=\mathfrak p\mathfrak q\), where
\(\mathfrak p\) and \(\mathfrak q\) are the invertible prime ideals
of \(\mathcal O\) obtained by contracting the two primes of
\(\mathcal O_K\) above \(p\). We use this notation throughout the
section. Since \(c\mathcal O_KI\subseteq I\) and \(p\nmid c\),
the lattice \(I\) is locally maximal at \(p\). Inclusion
identifies \(I/pI\) with \(\mathcal O_KI/p\mathcal O_KI\).
By the Chinese remainder theorem, this is the direct sum of two
one-dimensional spaces, on which \(\mathcal O_K\) acts through
its two residue maps to \(\mathbb F_p\). Under \(p^{-1}I/I\simeq I/pI\), these two spaces correspond to
$$
 U_{\mathfrak p}=\mathfrak p^{-1}I/I,
 \qquad U_{\mathfrak q}=\mathfrak q^{-1}I/I.
$$
Both subgroups have order \(p\), and
$$
 p^{-1}I/I=U_{\mathfrak p}\oplus U_{\mathfrak q}.
$$
We will show that the reduction of \(E\) is invariant under
translations by one of these two subgroups, with the same subgroup
for every argument. First, distribution gives a product of two
one-variable functions on each \(p^{-1}I/I\)-coset, using coordinates
from \(U_{\mathfrak p}\) and \(U_{\mathfrak q}\).
Lemma~\ref{lem:unified-fourier-lattice}(iii) then makes one factor
constant. A final comparison between cosets makes the choice of
subgroup independent of the coset.

\begin{lemma}\label{lem:lines}
Let \(H=(\mathbb Z/p^s\mathbb Z)^2\), with \(s\ge1\), and let
\(a,b\) be an \(\mathbb F_p\)-basis of \(H[p]\).
Suppose \(g:H\to k^\times\) is a function such that, for every
cyclic direct summand \(L\subseteq H\) of order \(p^s\) with
$$
 L[p]\notin\{\langle a\rangle,\langle b\rangle\},
$$
the function
\(x\mapsto\prod_{\ell\in L}g(x+\ell)\) is invariant under
translations by \(H[p]\). Then
$$
 g(x+a+b)g(x)=g(x+a)g(x+b)\qquad(x\in H).
$$
Thus, on each coset of \(H[p]\), the function \(g\) is a product
of functions of the separate coordinates.
\end{lemma}
\begin{proof}
Arguing in the group ring as in Lemma~\ref{lem:line-products}, we obtain
$$
 ([a]-[0])([b]-[0])\sum_L\sum_{\ell\in L}[\ell]
       =p^s([a]-[0])([b]-[0]),
$$
where \(L\) ranges over the summands in the statement. A complex
character \(\chi\) of \(H\) contributes only if
\(\chi(a)\ne1\) and \(\chi(b)\ne1\). Such a character has
order \(p^s\), and \(\ker\chi\) is a cyclic direct summand
of order \(p^s\) with
\((\ker\chi)[p]\notin\{\langle a\rangle,\langle b\rangle\}\).
Exactly one summand, \(L=\ker\chi\), therefore contributes
\(p^s\); all the others contribute zero.
Applying this identity to \(g\) and using the absence of
\(p\)-power torsion in \(k^\times\), we obtain the required equality.
Iterating this equality in the two coordinates, we find
$$g(x+ra+tb)=\frac{g(x+ra)g(x+tb)}{g(x)},$$
as claimed.
\end{proof}

\begin{theorem}\label{thm:dichotomy}
Suppose \(I\) is locally maximal at \(p\), and
\(\eta\equiv1\pmod{p\mathcal O_K}\) is a totally positive period.
Then at least one choice of \(\mathfrak r\in\{\mathfrak p,\mathfrak q\}\) satisfies
$$
E_{I,\eta}(x+a)\equiv E_{I,\eta}(x)\pmod{\mathfrak m}
\qquad(x\in G_{I,\eta},\ a\in U_{\mathfrak r}),
$$
where \(U_{\mathfrak p}=\mathfrak p^{-1}I/I\) and
\(U_{\mathfrak q}=\mathfrak q^{-1}I/I\) are the two
subgroups just described.
The choice of \(\mathfrak r\) is independent of~\(x\).
\end{theorem}
\begin{proof}
Since \((\eta-1)'=-(\eta-1)/\eta\), the valuations of
\(\eta-1\) at the two primes above \(p\) agree. Thus we may
write \(\eta-1=p^sB\), where \(s\ge1\),
\(B\in\mathcal O_K\), and both components of \(B\) in
\(\mathcal O_K/p\mathcal O_K\simeq\mathbb F_p\times\mathbb F_p\)
are nonzero. By the trace identity in the proof of
Lemma~\ref{lem:inert-translation}, these components are opposite.
These two scalars are distinct because \(p\) is odd. Thus the only
one-dimensional subspaces of \(I/pI\) preserved by multiplication
by \(B\) are the two summands described above.
Since \(B\) is a unit in \((\mathcal O_K)_{(p)}\), we have
\(BI_{(p)}=I_{(p)}\). Hence the full \(p\)-primary subgroup is
\(H=p^{-s}I/I\), and
$$
 H[p]=U_{\mathfrak p}\oplus U_{\mathfrak q}.
$$
Let \(L\subseteq H\) be a cyclic direct summand of order
\(p^s\) with \(L[p]\notin\{U_{\mathfrak p},U_{\mathfrak q}\}\),
and let \(J\) be its inverse image in \(K\).
Choose \(z\in I\) with \(L=\langle p^{-s}z\rangle\).
Multiplication by \(B\) does not preserve the line generated by
\(z\) modulo \(p\), so the entry \(B_{21}\) in the matrix
calculation of Lemma~\ref{lem:inert-translation} is a unit.
That calculation shows that \(G_{J,\eta}[p^\infty]\) is cyclic.
Applying Theorem~\ref{thm:local-cyclic-translation} to
\(E_{J,\eta}\), and then
Proposition~\ref{prop:distribution}(ii), we find that
\(\prod_{\ell\in L}E_{I,\eta}(x+\ell)\) is invariant
modulo \(\mathfrak m\) under translations by \(H[p]\).
Choose generators \(a\in U_{\mathfrak p}\) and
\(b\in U_{\mathfrak q}\). By Lemma~\ref{lem:lines}, on each
coset \(x+H[p]\) the reduction of \(E(x+ua+vb)\) is a product
of a function of \(u\) and a function of \(v\).

Both \(E\) and \(E^{-1}\) have integral Fourier transforms. For
\(E\), this follows from \eqref{eq:fourier}. For its inverse, we
use reflection and then take the Fourier transform to obtain
$$
E(x)^{-1}=\ang{x}E(-x)-\sqrt N\delta(x),\qquad
\widehat{E^{-1}}(y)=\lambda^{-1}E(y)-1.
$$
Applying Lemma~\ref{lem:unified-fourier-lattice}(iii), we see that
on each coset the reduction is constant in at least one coordinate.

It remains to show that the same subgroup works on every coset.
Otherwise there are two cosets on which the reduction of \(E\)
is nonconstant, depending only on \(u\) on one and only on \(v\)
on the other. Choose representatives \(x_1,x_2\) in that order
and put \(h=x_2-x_1\). Then
$$
 R_h(x_1+ua+vb)\equiv
 \frac{E(x_2+vb)}{E(x_1+ua)}\pmod{\mathfrak m},
$$
with both one-variable factors nonconstant.
All values of \(E\) are units, so the same holds for \(R_h\)
and \(R_h^{-1}\). The translation-ratio identity
\eqref{eq:translation-ratio} gives integrality of
\(\widehat{R_h}\). Taking the Fourier transform of that
identity and dividing by \(E(h)\) gives
$$
 \widehat{R_h^{-1}}(t)
 =\frac{R_h(-t)}{E(h)}+\sqrt N\delta(t)
  -\frac{\ang{h}^{-1}\ang{h;t}}{E(h)},
$$
which is also integral. Lemma~\ref{lem:unified-fourier-lattice}(iii),
applied to \(R_h\), now forces one of the two factors above to
be constant, a contradiction.
Thus the same subgroup among \(U_{\mathfrak p},U_{\mathfrak q}\)
leaves the reduction invariant on all cosets where it is nonconstant.
On the remaining cosets both subgroups do so. Consequently, one of
these subgroups leaves the reduction of \(E\) invariant on all of
\(G_{I,\eta}\).
\end{proof}

\begin{theorem}[Split Frobenius]
\label{thm:unoriented}
Let \(I\) be a pseudolattice with multiplier order \(\mathcal O\)
of conductor \(c\). At each fixed valuation above an odd split
prime \(p\nmid c\), at least one choice of
\(\mathfrak r\in\{\mathfrak p,\mathfrak q\}\) satisfies
$$
\frac{E_{\mathfrak r^{-1}I,\eps}(x)}{E_{I,\eps}(0)}
 \equiv\left(\frac{E_{I,\eps}(x)}{E_{I,\eps}(0)}\right)^p
 \pmod{\mathfrak m}
\qquad(x\in G_{I,\eps}).
$$
The same prime \(\mathfrak r\) works for all \(x\).
\end{theorem}
\begin{proof}
The two
residues of \(\eps\) lie in \(\mathbb F_p^\times\) and are
inverse, so they have the same order \(d\mid p-1\). Put $\eta=\eps^d$. Choose \(\mathfrak r\in\{\mathfrak p,\mathfrak q\}\) such
that the reduction of \(E_{I,\eta}\) is invariant under translations
by \(U_{\mathfrak r}\), as in Theorem~\ref{thm:dichotomy}, and
set \(J=\mathfrak r^{-1}I\).
Zero is fixed by \(\eps\), and the nonzero elements of \(J/I\)
form \((p-1)/d\) orbits of length \(d\). Dividing the orbit
distribution formula at \(x\in G_{I,\eps}\) by the same distribution formula at zero,
we obtain
$$
\frac{E_{J,\eps}(x)}{E_{I,\eps}(0)}
=\frac{E_{I,\eps}(x)}{E_{I,\eps}(0)}
 \prod_{O\subseteq(J/I)\setminus\{0\}}
 \frac{E_{I,\eta}(x+h_O)}{E_{I,\eta}(h_O)}.
$$
By Theorem~\ref{thm:dichotomy} and the power identity
\eqref{eq:power}, each quotient is congruent to
\(\bigl(E_{I,\eps}(x)/E_{I,\eps}(0)\bigr)^d\). The resulting
exponent is \(1+d(p-1)/d=p\), as required.
\end{proof}

\subsection{A value off the unit circle}

To distinguish the roles of \(\mathfrak p\) and \(\mathfrak q\) in reciprocity, we need a nonzero \(x\in G\) for which \(E(x)\) is not a root of unity. We first show that the required value exists whenever \(|G|\) is sufficiently large.

\begin{lemma}\label{lem:nonroot-large-array}
If \(|G|=N\ge25\), some nonzero \(x\in G\) satisfies \(|E(x)|\ne1\).
\end{lemma}
\begin{proof}
Suppose that \(|E(x)|=1\) for every \(x\ne0\). By the conjugation formula, this would imply that
\(E(x)^2=\ang{x}^{-1}\) for \(x\ne0\). Using the Fourier relation
at zero and the Gauss sum, we would obtain
$$
 \sum_{x\ne0}E(x)=E(0)(\lambda \sqrt{N}-1),\qquad
 \sum_{x\ne0}E(x)^2=\lambda^3\sqrt{N}-1,
 \qquad |\lambda|=1.
$$
The first sum would therefore have absolute value greater than \(\sqrt{N}(\sqrt{N}-1)\),
since \(E(0)=(\sqrt{N}+\sqrt{N+4})/2>\sqrt{N}\).
Multiply all summands by the same complex number of absolute value one
so that their sum is positive real, and apply Cauchy--Schwarz to their
real parts. Using
\((\operatorname{Re}z)^2=(1+\operatorname{Re}(z^2))/2\) for
\(|z|=1\), we obtain
$$
\begin{aligned}
 \left|\sum_{x\ne0}E(x)\right|^2
 \le\frac{N-1}{2}
       \left(N-1+\left|\sum_{x\ne0}E(x)^2\right|\right)
 \le\frac{(N-1)(N+\sqrt{N})}2.
\end{aligned}
$$
For \(N\ge25\) this is smaller than \(N(\sqrt{N}-1)^2\), a contradiction.
\end{proof}

Since \(|G_{I,\varepsilon^r}|=\operatorname{Tr}(\varepsilon^r)-2\)
tends to infinity, there is such a value for every sufficiently large
power of the period.

\section{Reciprocity law for split primes}
\label{sec:exact-ray-reciprocity}

Let \(I\) be a pseudolattice, with multiplier order
\(\mathcal O=(I:I)=\mathbb Z+c\mathcal O_K\). Fix the period
\(\varepsilon\), writing \(E_I(x)\) when there is no ambiguity.
We use invertible ideals of \(\mathcal O\) to translate \(I\).
If \(\mathfrak a\) is an integral invertible ideal prime to \(c\), then we claim that
\(\mathfrak a^{-1}I\) has the same multiplier order and period as
\(I\), and
$$
 I\subseteq\mathfrak a^{-1}I,\qquad
 [\mathfrak a^{-1}I:I]=N\mathfrak a
       :=N(\mathfrak a\mathcal O_K).
$$
To verify the index formula, consider one rational prime \(\ell\)
at a time. If \(\ell\mid c\), then
\(\mathfrak a_{(\ell)}=\mathcal O_{(\ell)}\), so the
\(\ell\)-primary component of \(\mathfrak a^{-1}I/I\)
is trivial. If \(\ell\nmid c\), then
\(\mathcal O_{(\ell)}=(\mathcal O_K)_{(\ell)}\), and
\(I_{(\ell)}\) is a principal fractional ideal of this ring.
Indeed, by the Chinese remainder theorem, a fractional
\(\mathcal O_K\)-ideal has an element with its prescribed
valuations at all primes above \(\ell\); allowing denominators
prime to \(\ell\) makes this element a generator.
After cancelling such a generator, the \(\ell\)-primary
component has the same order as that of
\((\mathfrak a\mathcal O_K)^{-1}/\mathcal O_K\).
Taking the product over \(\ell\) gives the asserted index.
For \(\alpha\in K\),
$$
 \alpha(\mathfrak a^{-1}I)\subseteq\mathfrak a^{-1}I
 \quad\Longleftrightarrow\quad \alpha I\subseteq I,
$$
by multiplying by \(\mathfrak a\) in one direction and by
\(\mathfrak a^{-1}\) in the other. Thus \(\mathfrak a^{-1}I\)
and \(I\) have the same multiplier order.

For an integer \(n\ge1\), let \(C_{\mathcal O}^+(n)\) be
the group of invertible fractional \(\mathcal O\)-ideals prime
to \(cn\), modulo principal ideals \(\alpha\mathcal O\)
satisfying
$$
 \alpha,\alpha'>0,\qquad
 \alpha\in\mathcal O_{(\ell)}^\times\quad(\ell\mid c),\qquad
 \alpha-1\in n\mathcal O_{(\ell)}\quad(\ell\mid n).
$$
Here, as above, \(\mathcal O_{(\ell)}\) consists of fractions
\(a/b\) with \(a\in\mathcal O\) and \(\ell\nmid b\).
The unit condition means that both \(\alpha\) and
\(\alpha^{-1}\) admit such expressions.

The unit condition at conductor primes is essential. Extension and
contraction identify the integral ideals prime to \(cn\) in the two
orders, and this correspondence extends multiplicatively to fractional
ideals. Under this identification, let \(\alpha\in K^\times\) be totally
positive and satisfy
$$
 \alpha-1\in cn(\mathcal O_K)_{(\ell)}\qquad(\ell\mid cn).
$$
Since \(c(\mathcal O_K)_{(\ell)}\subseteq\mathcal O_{(\ell)}\),
these congruences imply
\(\alpha-1\in n\mathcal O_{(\ell)}\) for \(\ell\mid n\).
At \(\ell\mid c\), they also give
$$
 \alpha\in1+c(\mathcal O_K)_{(\ell)}
             \subseteq\mathcal O_{(\ell)}^\times.
$$
Thus \(\alpha\) satisfies the defining conditions for
\(C_{\mathcal O}^+(n)\). Conversely, those conditions imply
\(\alpha-1\in n(\mathcal O_K)_{(\ell)}\) for \(\ell\mid n\),
the usual ray congruences modulo \(n\mathcal O_K\).
By class field theory, we obtain the order ray class field
\(H_{\mathcal O,n}^+\), with
$$
 H_n^+\subseteq H_{\mathcal O,n}^+\subseteq H_{cn}^+,\qquad
 \operatorname{Gal}(H_{\mathcal O,n}^+/K)=C_{\mathcal O}^+(n).
$$
Here \(H_n^+\) denotes the usual narrow ray class field of
\(n\mathcal O_K\). For an \(\mathcal O\)-ideal \(\mathfrak a\),
its Artin symbol means that of \(\mathfrak a\mathcal O_K\).
Conjugation of \(K\) preserves the defining conditions, so
\(H_{\mathcal O,n}^+/\mathbb Q\) is Galois.

We will also use surjectivity of the maps
\(C_{\mathcal O}^+(n')\to C_{\mathcal O}^+(n)\) for \(n\mid n'\).
Given a class in
\(C_{\mathcal O}^+(n)\), choose an ideal representative
\(\mathfrak a\). By weak approximation, choose a totally positive
\(\alpha\) satisfying the level-\(n\) conditions such that
\(\alpha\mathfrak a\) is prime to the additional primes dividing
\(n'\).
Then clear any remaining denominators by a positive integer congruent
to one modulo \(cn'\). This gives an integral representative prime to
\(cn'\) in the original class.

Choose \(m\) divisible by four and by twice the exponent of
\(G_{I,\varepsilon}\), put \(H=H_{\mathcal O,m}^+\), and write
\(\sigma_{\mathfrak a}\) for its arithmetic Artin automorphism.
This auxiliary modulus accommodates every \(x\in G_{I,\varepsilon}\),
the Gaussian factors \(\ang{x}_I\), and \(\sqrt\varepsilon\) at once.
After proving reciprocity at this level, we will descend each normalized
value at \(x\) to the modulus given by the additive order of \(x\).
In the rest of this section, all acting ideals are integral invertible
\(\mathcal O\)-ideals.

\begin{lemma}\label{lem:exact-ray-indexing}
For \(\mathfrak a\) prime to \(cm\), the function
\(E_{\mathfrak a^{-1}I}(x)\), with \(x\in G_{I,\varepsilon}\),
depends only on the ideal class \([\mathfrak a]\) in
\(C_{\mathcal O}^+(m)\). Moreover,
$$
 \ang{x}_{\mathfrak a^{-1}I}=\ang{x}_I^{N\mathfrak a},
 \qquad
 \sigma_{\mathfrak a}(\ang{x}_I)=\ang{x}_I^{N\mathfrak a},
 \qquad E_I(0),\ \ang{x}_I\in H.
$$
\end{lemma}
\begin{proof}
The inclusion \(I\subseteq\mathfrak a^{-1}I\) induces an isomorphism
between \(G_{I,\varepsilon}\) and \(G_{\mathfrak a^{-1}I,\varepsilon}\),
since its index is prime to their common order. We use this isomorphism
to identify the two groups.
Suppose that \(\mathfrak b=\alpha\mathfrak a\) is another integral
representative, with \(\alpha\) totally positive and satisfying the
finite conditions in the definition of \(C_{\mathcal O}^+(m)\).
By positive homothety~\eqref{eq:homothety},
\(E_{\mathfrak b^{-1}I}(x)=E_{\mathfrak a^{-1}I}(\alpha x)\).
The congruences \(\alpha-1\in m\mathcal O_{(\ell)}\) for
\(\ell\mid m\) mean that the coordinates of
\((\alpha-1)/m\) in a \(\mathbb Z\)-basis of \(\mathcal O\)
have denominators prime to \(m\). We may therefore choose an
integer \(b\), prime to \(m\), such that
\(b(\alpha-1)\in m\mathcal O\). Since \(mx\in I\),
we obtain
$$
 b(\alpha-1)x\in I\subseteq\mathfrak a^{-1}I.
$$
Also, integrality of \(\mathfrak b=\alpha\mathfrak a\) gives
$$
 \alpha I=\mathfrak a^{-1}\mathfrak b I
   \subseteq\mathfrak a^{-1}I,
$$
and hence \(m(\alpha-1)x\in\mathfrak a^{-1}I\).
As \((b,m)=1\), B\'ezout's identity now gives
\(\alpha x\equiv x\pmod{\mathfrak a^{-1}I}\), and therefore
$$
 E_{\mathfrak a^{-1}I}(\alpha x)=E_{\mathfrak a^{-1}I}(x).
$$
This also explains why \(\alpha\) need not be integral.

Note that \(\omega_{\mathfrak a^{-1}I}=N\mathfrak a\,\omega_I\). 
Since $N\mathfrak a$ is odd, the inclusion also preserves 
the sign function modulo two.
Substituting this comparison and the preserved sign
function into the Gaussian formula gives the first identity. 
The root of unity \(\ang{x}_I\) has order dividing
twice the exponent of \(G_{I,\varepsilon}\), and hence dividing
\(m\). The second identity follows from cyclotomic reciprocity in
\(K(\zeta_m)\subseteq H_m^+\subseteq H\).

Finally, \(E_I(0)=\sqrt\varepsilon\). If
\(\sqrt\varepsilon\notin K\), the discriminant of
\(T^2-\varepsilon\) is \(4\varepsilon\). Since
\(\varepsilon\) is a unit, \(K(\sqrt\varepsilon)/K\) has
finite conductor dividing \((4)\). This extension is real at both
real places of \(K\), so \(E_I(0)\in H\).
\end{proof}

\begin{proposition}\label{prop:unordered-ray-action}
Every \(E_I(x)/E_I(0)\) belongs to \(H\). For every
\(\mathfrak a\) prime to \(cm\), one of the following identities holds
for all \(x\) simultaneously:
$$
 \sigma_{\mathfrak a}\left(\frac{E_I(x)}{E_I(0)}\right)
   =\frac{E_{\mathfrak a^{-1}I}(x)}{E_I(0)},
 \qquad\text{or}\qquad
 \sigma_{\mathfrak a}\left(\frac{E_I(x)}{E_I(0)}\right)
   =\frac{E_{(\mathfrak a')^{-1}I}(x)}{E_I(0)}.
$$
The same assertion holds after replacing \(I\) by any ideal translate.
\end{proposition}
\begin{proof}
Take a finite Galois extension \(F/\mathbb Q\) containing \(H\) and
the values on all the ideal translates indexed by
\(C_{\mathcal O}^+(m)\). There are only finitely many such values,
by Lemma~\ref{lem:exact-ray-indexing}. Fix
\(g\in\operatorname{Gal}(F/K)\). By Chebotarev's density theorem, there are infinitely
many rational primes whose Frobenius conjugacy class contains \(g\).
Discard the finitely many dividing \(cm\). The remaining primes split in \(K\).
Over each such prime, choose a prime \(\mathfrak m\) of \(F\)
whose Frobenius is exactly \(g\). If \(g|_H=\sigma_{\mathfrak a}\),
then the contracted \(\mathcal O\)-ideal
\(\mathfrak p=\mathfrak m\cap\mathcal O\) represents
\([\mathfrak a]\), and \(\mathfrak p'\) represents
\([\mathfrak a']\).

At every such split prime, \(I\) is locally maximal, and
Theorem~\ref{thm:unoriented} applies with the contracted primes
\(\mathfrak p,\mathfrak p'\). Combining it with the Frobenius congruence, we
obtain one of the two asserted formulas modulo \(\mathfrak m\),
with \(g\) in place of \(\sigma_{\mathfrak a}\).
One alternative holds at infinitely many of these primes, with the same
alternative for all \(x\). Fix that alternative. For each \(x\),
the difference between its two sides is a fixed algebraic number
divisible by infinitely many primes, and hence is zero. Thus the chosen
identity holds for every \(x\).

If \(g\) fixes \(H\), both ideal classes are trivial, so both
candidates are the original function. Thus every element of
\(\operatorname{Gal}(F/H)\) fixes the normalized values, proving that
they belong to \(H\). For general \(g\), we obtain the two asserted
possibilities for its restriction \(\sigma_{\mathfrak a}\).
Apply the same argument to each translated lattice.
\end{proof}

\begin{proposition}\label{prop:nonroot-orientation}
If \(E_I(x)\) is not a root of unity for some \(x\ne0\), then, for
every \(\mathfrak a\) prime to \(cm\) and every \(x\in G_{I,\varepsilon}\),
$$
 \sigma_{\mathfrak a}\left(\frac{E_I(x)}{E_I(0)}\right)
     =\frac{E_{\mathfrak a^{-1}I}(x)}{E_I(0)}.
$$
\end{proposition}
\begin{proof}
Let \(s_1,s_2\) be the two real sign classes in
\(C_{\mathcal O}^+(m)\). Represent \(s_i\) by a principal
ideal whose generator satisfies the finite conditions in the definition
of \(C_{\mathcal O}^+(m)\), is negative at the \(i\)-th
real place, and is positive at the other real place. Such generators
exist by weak approximation. Complex conjugation on
\(H\) is \(\sigma_{s_1}\), and ideal conjugation interchanges
\(s_1\) and \(s_2\). Put \(J=\mathfrak a^{-1}I\), and choose
an integral generator \(\alpha\) representing \(s_1\). As in the
proof of Lemma~\ref{lem:exact-ray-indexing}, we have
\(\alpha x\equiv x\pmod J\). By
Proposition~\ref{lem:mixed-homothety} and reflection, we obtain
for \(x\ne0\)
$$
 E_{\alpha^{-1}J}(x)=E_J(-x)^{-1}
                    =\ang{x}_J E_J(x).
$$
Thus replacing \([\mathfrak a]\) by \([\mathfrak a]s_1\)
replaces \(E_J(x)\) by \(\ang{x}_J E_J(x)\), where
\(J=\mathfrak a^{-1}I\). Replacing \([\mathfrak a]\)
by \([\mathfrak a]s_2\) replaces \(E_J(x)\) by
\(E_J(x)^{-1}\). Both statements concern \(x\ne0\).

Suppose the direct-ideal formula fails for
\(\mathfrak a\) at some \(x\). Proposition~\ref{prop:unordered-ray-action} then
forces the conjugate-ideal formula for \(\mathfrak a\) at every
\(x\). Apply the proposition also to \([\mathfrak a]s_1\). Complex conjugation
fixes \(E_I(0)\), so
$$
 \sigma_{\mathfrak a s_1}\left(\frac{E_I(x)}{E_I(0)}\right)
   =\ang{x}_I^{N\mathfrak a}
      \sigma_{\mathfrak a}\left(\frac{E_I(x)}{E_I(0)}\right).
$$
The direct-ideal alternative for \([\mathfrak a]s_1\) would give
\(\ang{x}_I^{N\mathfrak a}E_{\mathfrak a^{-1}I}(x)/E_I(0)\)
as the right-hand side. Comparing this with the preceding identity
would imply the direct-ideal formula for \(\mathfrak a\), contrary
to our assumption. Hence the conjugate-ideal alternative holds for
\([\mathfrak a]s_1\) at every \(x\).
Since \(([\mathfrak a]s_1)'=[\mathfrak a']s_2\), this gives
\(1/(E_{(\mathfrak a')^{-1}I}(x)E_I(0))\) for \(x\ne0\).
Combining this with the conjugate-ideal alternative for
\(\mathfrak a\), we obtain
$$
 \ang{x}_I^{N\mathfrak a}
       \frac{E_{(\mathfrak a')^{-1}I}(x)}{E_I(0)}
       =\frac{1}{E_{(\mathfrak a')^{-1}I}(x)E_I(0)}.
$$
Thus \(E_{(\mathfrak a')^{-1}I}(x)^2=\ang{x}_I^{-N\mathfrak a}\),
so every value at \(x\ne0\) on this lattice would be a root of unity.
On the other hand, the conjugate-ideal alternative gives
\(\sigma_{\mathfrak a}(E_I(x))=\pm E_{(\mathfrak a')^{-1}I}(x)\),
since \(\sigma_{\mathfrak a}(E_I(0))=\pm E_I(0)\). This contradicts
the hypothesis. At \(x=0\) both normalized values are one.
\end{proof}

\begin{theorem}\label{thm:exact-normalized-artin}
For every period $\varepsilon$, every \(x\in G_{I,\varepsilon}\), and every
\(\mathfrak a\) prime to \(cm\),
$$
 \frac{E_{I,\varepsilon}(x)}{E_{I,\varepsilon}(0)}\in H,
 \qquad
 \sigma_{\mathfrak a}\left(
       \frac{E_{I,\varepsilon}(x)}{E_{I,\varepsilon}(0)}\right)
     =\frac{E_{\mathfrak a^{-1}I,\varepsilon}(x)}
             {E_{I,\varepsilon}(0)}.
$$
\end{theorem}
\begin{proof}
Membership in \(H\) follows from Proposition~\ref{prop:unordered-ray-action}. Choose two sufficiently large consecutive
integers \(r,r+1\). By Lemma~\ref{lem:nonroot-large-array} and
Proposition~\ref{prop:nonroot-orientation}, we have the Artin formula
at both periods \(\varepsilon^r\) and \(\varepsilon^{r+1}\).
The multiplier order remains \(\mathcal O\) when the period changes.
Choose a common multiple \(m'\) of \(m\) and the auxiliary
levels for \(\varepsilon^r\) and \(\varepsilon^{r+1}\).
Choose an integral ideal \(\mathfrak b\), prime to \(cm'\),
representing the class of \(\mathfrak a\) in
\(C_{\mathcal O}^+(m)\). Let \(\widetilde\sigma\) be the
Artin automorphism of \(\mathfrak b\) in
\(H_{\mathcal O,m'}^+\). Then
\(\widetilde\sigma|_H=\sigma_{\mathfrak a}\), and both
higher-period laws hold for \(\mathfrak b\) and
\(\widetilde\sigma\). For \(x\in G_{I,\varepsilon}\), we have
by~\eqref{eq:power}
$$
 \frac{E_{I,\varepsilon^r}(x)}{E_{I,\varepsilon^r}(0)}
   =\left(\frac{E_{I,\varepsilon}(x)}{E_{I,\varepsilon}(0)}\right)^r,
$$
and similarly for \(r+1\) and for every translated lattice. The ratio
of the two sides of the Artin formula has both its \(r\)-th and \((r+1)\)-st
powers equal to one, and is therefore one. Representative independence
at level \(m\) now gives the formula for the original ideal.
\end{proof}

We chose \(m\) so that the proof applied simultaneously to all
\(x\in G_{I,\varepsilon}\). For a fixed \(x\), we can replace
this level by the additive order of \(x\).

\begin{corollary}\label{cor:individual-label-conductor}
\label{cor:oriented-split-frobenius}
Let \(x\in G_{I,\varepsilon}\) have additive order \(d\). Then
$$
 \frac{E_{I,\varepsilon}(x)}{E_{I,\varepsilon}(0)}
       \in H_{\mathcal O,d}^+,
 \qquad
 \sigma_{\mathfrak a}\left(
       \frac{E_{I,\varepsilon}(x)}{E_{I,\varepsilon}(0)}\right)
       =\frac{E_{\mathfrak a^{-1}I,\varepsilon}(x)}
               {E_{I,\varepsilon}(0)}
$$
for every integral invertible \(\mathcal O\)-ideal \(\mathfrak a\)
prime to \(cd\).
Consequently, if \(p\nmid cd\) splits in \(K\), let
\(\mathfrak p\subseteq\mathcal O\) be the contraction of one of the
primes above \(p\). At every prime \(\mathfrak m\) above
\(\mathfrak p\mathcal O_K\),
$$
 \frac{E_{\mathfrak p^{-1}I,\varepsilon}(x)}{E_{I,\varepsilon}(0)}
 \equiv
 \left(\frac{E_{I,\varepsilon}(x)}{E_{I,\varepsilon}(0)}\right)^p
 \pmod{\mathfrak m}.
$$
This includes \(p=2\) when \(cd\) is odd. The unnormalized value
belongs to \(H_{\mathcal O,d}^+K(\sqrt\varepsilon)\). In particular,
the normalized value belongs to the usual narrow ray field \(H_{cd}^+\).
\end{corollary}
\begin{proof}
The assertion is immediate for \(x=0\). For \(x\ne0\), repeat
the B\'ezout argument in Lemma~\ref{lem:exact-ray-indexing}, with
\(d\) in place of \(m\). Indeed, if
\(\mathfrak b=\alpha\mathfrak a\) represents the same class
at level \(d\), choose an integer \(b\), prime to \(d\),
with \(b(\alpha-1)\in d\mathcal O\). Then both
\(b(\alpha-1)x\) and \(d(\alpha-1)x\) lie in
\(\mathfrak a^{-1}I\), so \((\alpha-1)x\) lies there as well.
Together with positive homothety, this shows that
\(E_{\mathfrak a^{-1}I,\varepsilon}(x)\) depends only on
\([\mathfrak a]\in C_{\mathcal O}^+(d)\). Since the index
\([\mathfrak a^{-1}I:I]\) is prime to \(d\), the image of
\(x\) in \(K/\mathfrak a^{-1}I\) still has order \(d\).

Choose \(m\) as above; in particular, \(d\mid m\). Put \(U=E_{I,\varepsilon}(x)/E_{I,\varepsilon}(0)\).
For a class in the kernel of
\(C_{\mathcal O}^+(m)\to C_{\mathcal O}^+(d)\), choose an
integral representative \(\mathfrak b\) prime to \(cm\).
The exact Artin law and level-\(d\) independence give
$$
 \sigma_{\mathfrak b}(U)
 =\frac{E_{\mathfrak b^{-1}I,\varepsilon}(x)}{E_{I,\varepsilon}(0)}
 =U.
$$
Thus \(U\) lies in the fixed field
\(H_{\mathcal O,d}^+\).
For an ideal prime to \(cd\), choose a representative of its
level-\(d\) class prime to \(cm\), apply the theorem, and use
representative independence again.
This proves the asserted Artin law. Reducing it at an unramified
prime gives the congruence, since
\(H_{\mathcal O,d}^+\subseteq H_{cd}^+\). Finally, multiply by
\(E_{I,\varepsilon}(0)=\sqrt\varepsilon\) for the assertion about
the unnormalized value.
\end{proof}

\section{Stark units}
\label{sec:sharp-stark-reciprocity}

Let \(\mathfrak f\subsetneq\mathcal O_K\) be a nonzero ideal, and let
\(\infty_1\) be the selected real embedding. Put
$$
 \mathcal B=\operatorname{Cl}_{\mathfrak f\infty_2}(K),
 \qquad H=H_{\mathfrak f\infty_2}.
$$
Let \(r\in\mathcal B\) be the sign class at \(\infty_2\), represented
by a principal ideal with generator congruent to one modulo
\(\mathfrak f\), positive at \(\infty_1\), and negative at
\(\infty_2\). Write \(\zeta_{\mathcal B}(s,b)\) for the partial zeta
function of \(b\in\mathcal B\). Stark's positive number
\cite{Sta76}, with parameter \(m=1\), is
$$
 \epsilon_b=
 \exp\bigl(\zeta_{\mathcal B}'(0,b)-\zeta_{\mathcal B}'(0,br)\bigr).
$$
In particular, \(\epsilon_{br}=\epsilon_b^{-1}\); if \(r=1\), all
these numbers equal one. The theorem below proves the unit, reciprocity, and archimedean assertions of Stark's conjecture for this family~\cite{Sta76,Sta80}.
We do not address Tate's additional square-root refinement~\cite{Tate84},
which predicts that \(H(\sqrt{\epsilon_b})/K\) is abelian.

Let \(\varepsilon=\varepsilon_{\mathfrak f}>1\) generate the totally
positive units congruent to one modulo \(\mathfrak f\), and put
$$
 t=\left|\ker\left(
       \operatorname{Cl}_K^+(\mathfrak f)\longrightarrow\mathcal B
       \right)\right|\in\{1,2\}.
$$
For an integral ideal \(\mathfrak a\) prime to \(\mathfrak f\) and
representing \(b\), the identity of
\cite[Section~2.3 and Proposition~5]{RW26} takes the form
$$
 \epsilon_b=
 \left|E_{\mathfrak f\mathfrak a^{-1},\varepsilon}(1)\right|^{-t}.
$$
The class of \(1\) is fixed by \(\varepsilon\), since
\(\varepsilon-1\in\mathfrak f\subseteq\mathfrak f\mathfrak a^{-1}\),
and is nonzero: \(1\in\mathfrak f\mathfrak a^{-1}\) would imply
\(\mathfrak a\subseteq\mathfrak f\), contrary to coprimality.
The formula for \(\epsilon_b\) in terms of \(E\) holds for every such
representative \(\mathfrak a\); only the absolute value of \(E\) is
being identified here.

The reciprocity theorem of the preceding section uses integer moduli.
The following lemma recovers the ideal modulus \(\mathfrak f\)
using Artin symbols at prime ideals of \(K\) above split rational primes.

\begin{lemma}\label{lem:chebotarev-ray-descent}
Let \(H/K\) be a ray class field with group \(C\). Suppose that
\(u_b\in K^{\mathrm{ab}}\), \(b\in C\), satisfy
$$
 \operatorname{Art}(\mathfrak p)(u_b)=u_{b[\mathfrak p]}
$$
for all but finitely many prime ideals \(\mathfrak p\) of \(K\)
lying above split rational primes. Then \(u_b\in H\) and
\(\operatorname{Art}(a)(u_b)=u_{ba}\) for every \(a,b\in C\).
\end{lemma}
\begin{proof}
Put \(F=H(u_b:b\in C)\), a finite abelian extension of \(K\).
By Chebotarev's density theorem, every
\(\sigma\in\operatorname{Gal}(F/K)\) occurs as Frobenius at
infinitely many prime ideals of \(K\) above split rational primes.
Indeed, prime ideals above inert rational primes have density zero
among the prime ideals of \(K\), and only finitely many rational
primes ramify in \(K\).
The assumed formula therefore determines \(\sigma(u_b)\), for
every \(b\), from \(\sigma|_H\). In particular,
\(\operatorname{Gal}(F/H)\) fixes every \(u_b\), proving both assertions.
\end{proof}

\begin{theorem}[Stark reciprocity]\label{thm:sharp-stark}
One has
$$
 \epsilon_b\in\mathcal O_H^\times,
 \qquad \operatorname{Art}(a)(\epsilon_b)=\epsilon_{ba}
 \quad(a,b\in\mathcal B).
$$
Every conjugate extending \(\infty_1\) is positive, and every conjugate
extending \(\infty_2\) has absolute value one. If \(r=1\), all these
units equal one.
\end{theorem}
\begin{proof}
The case \(r=1\) is immediate, so assume \(r\ne1\). Choose an integral
ideal \(\mathfrak a\) prime to \(\mathfrak f\) representing \(b\), and
put \(I=\mathfrak f\mathfrak a^{-1}\). The value
\(E_{I,\varepsilon}(1)\) is an algebraic unit by
Theorem~\ref{cor:algebraic-units}, and belongs to \(K^{\mathrm{ab}}\):
its quotient by \(\sqrt\varepsilon\) belongs there by
Theorem~\ref{thm:exact-normalized-artin}, while
\(K(\sqrt\varepsilon)/K\) has degree at most two.

Suppose first that \(t=2\). The conjugation formula of
Proposition~\ref{prop:powerconj} gives
$$
 \epsilon_b
 =\ang{1}_{I,\varepsilon}^{-1}E_{I,\varepsilon}(1)^{-2}.
$$
Thus \(\epsilon_b\) is an algebraic unit in \(K^{\mathrm{ab}}\).
For every prime ideal \(\mathfrak p\) above a sufficiently large
split rational prime,
squaring the normalized Artin law removes the possible sign of
\(\sqrt\varepsilon\). Together with the Gaussian covariance in
Lemma~\ref{lem:exact-ray-indexing}, this gives
$$
 \operatorname{Art}(\mathfrak p)(\epsilon_b)
 =\ang{1}_{\mathfrak p^{-1}I,\varepsilon}^{-1}
    E_{\mathfrak p^{-1}I,\varepsilon}(1)^{-2}
 =\epsilon_{b[\mathfrak p]},
$$
since \(\mathfrak a\mathfrak p\) represents \(b[\mathfrak p]\).

Suppose now that \(t=1\). The sign class at \(\infty_1\) is then
trivial, so there is a unit \(\nu\equiv1\pmod{\mathfrak f}\) with
\(\nu<-1\) and \(\nu'>0\). Write \(\nu^2=\varepsilon^j\).
The integer \(j\) is odd: if it were even, then
\(\nu=\pm\varepsilon^{j/2}\) would have equal signs at the real
places. Replacing \(\nu\) by
\(\nu\varepsilon^{-(j-1)/2}\), we may take
\(\nu=-\sqrt\varepsilon\), still congruent to one modulo
\(\mathfrak f\). Lemma~\ref{lem:half-period-positivity} therefore
gives \(E_{I,\varepsilon}(1)>0\), so
$$
 \epsilon_b=E_{I,\varepsilon}(1)^{-1}.
$$
Again \(\epsilon_b\) is an algebraic unit in \(K^{\mathrm{ab}}\).
Since \(\sqrt\varepsilon=-\nu\in K\), the normalized Artin law
has no sign ambiguity and gives
$$
 \operatorname{Art}(\mathfrak p)(\epsilon_b)
 =E_{\mathfrak p^{-1}I,\varepsilon}(1)^{-1}
 =\epsilon_{b[\mathfrak p]}
$$
for every prime ideal \(\mathfrak p\) above a sufficiently large
split rational prime.

In both cases, Lemma~\ref{lem:chebotarev-ray-descent}, applied directly
to \((\epsilon_b)_{b\in\mathcal B}\), proves membership in \(H\) and
the full Artin law. All conjugates over \(\infty_1\) are among the
positive numbers \(\epsilon_b\). At \(\infty_2\), complex conjugation
corresponds to \(r\). Thus, for an embedding \(\tau\) extending
\(\infty_2\),
$$
 \overline{\tau(\epsilon_b)}
 =\tau(\epsilon_{br})=\tau(\epsilon_b)^{-1},
$$
which proves the absolute-value assertion.
\end{proof}
\subsection{The field generated by the units}

We now determine the field generated by these units, including the effect
of additional Euler factors in the modulus. For a character \(\chi\)
of \(\mathcal B\), put
$$
 L_{\mathfrak f}(s,\chi)
   =\sum_{b\in\mathcal B}\chi(b)\zeta_{\mathcal B}(s,b),
 \qquad
 D_{\mathfrak f}
   =\bigcap_{\substack{\chi(r)=-1\\L_{\mathfrak f}'(0,\chi)\ne0}}
                  \ker\chi,
$$
where an empty intersection means \(\mathcal B\).

\begin{proposition}\label{prop:generated-field-final}
One has
$$
 K(\epsilon_1)=K(\epsilon_b:b\in\mathcal B)=H^{D_{\mathfrak f}}.
$$
If \(r\ne1\) and every \(\chi\) with \(\chi(r)=-1\) satisfies
\(L_{\mathfrak f}'(0,\chi)\ne0\), this field equals \(H\).
\end{proposition}
\begin{proof}
Taking the Fourier transform of the defining logarithm gives
$$
 \sum_{b\in\mathcal B}\chi(b)\log\epsilon_b
   =(1-\chi(r))L_{\mathfrak f}'(0,\chi).
$$
By the Artin law, \(a\in\mathcal B\) fixes all the units if and
only if the real function \(b\mapsto\log\epsilon_b\) is invariant
under \(b\mapsto ba\). Fourier inversion makes this equivalent to
\(\chi(a)=1\) for every character with nonzero Fourier coefficient.
Thus the common stabilizer is \(D_{\mathfrak f}\), proving
\(K(\epsilon_b:b\in\mathcal B)=H^{D_{\mathfrak f}}\).
Moreover, \(K(\epsilon_1)/K\) is Galois because \(H/K\) is abelian,
so it contains every conjugate \(\epsilon_b\). This proves the
remaining equality.

For the last assertion, choose \(\chi_0\) with \(\chi_0(r)=-1\).
An element in the kernels of all characters with \(\chi(r)=-1\)
also lies in the kernel of every character with \(\chi(r)=1\), since
\(\chi=(\chi_0\chi)/\chi_0\) is a quotient of two characters which
take the value \(-1\) on \(r\).
Thus the common kernel is trivial, so \(D_{\mathfrak f}=\{1\}\) and
\(H^{D_{\mathfrak f}}=H\).
\end{proof}

\subsection{Unitary conjugates and Zauner's conjecture}
\label{sec:unitary-zauner}

The reciprocity law gives unitary conjugates of the arithmetic finite quantum
dilogarithms.

\begin{proposition}\label{prop:unitary-conjugates}
Let \(I\subseteq K\) be a rank-two lattice and let
\(\varepsilon>1\) be a totally positive unit such that \(\eps I=I\).
Then every automorphism \(\tau\) of
\(\overline{\mathbb Q}\) inducing the nontrivial automorphism of
\(K\) satisfies
$$
 \bigl|\tau(E_{I,\varepsilon}(x))\bigr|=1
 \qquad(0\ne x\in G_{I,\varepsilon}).
$$
\end{proposition}
\begin{proof}
Choose the auxiliary ray field \(H\) as in
Section~\ref{sec:exact-ray-reciprocity}. It contains
\(\sqrt\varepsilon\) by Lemma~\ref{lem:exact-ray-indexing} and all
\(E(x)/\sqrt\varepsilon\) by Theorem~\ref{thm:exact-normalized-artin}.
Let \(c\) be complex conjugation and put
\(g=\tau^{-1}c\tau\). Since \(g\) fixes \(K\), it
preserves the ray class field \(H\). The restriction \(g|_H\)
is the second real sign class. By
Theorem~\ref{thm:exact-normalized-artin} and
Proposition~\ref{lem:mixed-homothety}, for \(x\ne0\) we have
$$
 g\left(\frac{E(x)}{\sqrt\varepsilon}\right)
       =\frac{1}{\sqrt\varepsilon E(x)}.
$$
Since \(K(\sqrt\varepsilon)\) is totally real, \(g\) fixes
\(\sqrt\varepsilon\). Therefore \(g(E(x))=E(x)^{-1}\),
and applying \(\tau\) gives
\(\overline{\tau(E(x))}=\tau(E(x))^{-1}\).
\end{proof}

By the argument of~\cite[Theorem~1.46]{AFK25},
Proposition~\ref{prop:unitary-conjugates}, together with the
identity of~\cite[Theorem~7]{RW26}, implies the existence of
\(M^2\) complex equiangular lines in \(\mathbb C^M\) for every
\(M\ge4\). Together with the known constructions in dimensions
two and three, this proves the existence assertion of Zauner's
conjecture in all dimensions. See also~\cite{AFK26} for the
higher-rank twisted convolution identity and the construction
of ghost \(r\)-SICs.

\appendix
\section{Distribution for arbitrary lattices}
\label{sec:orbit-distribution}

Here we prove Proposition~\ref{prop:distribution}. We use the following analytic fact from \cite[Section~2.2, before Proposition~2]{RW26}. The function
\(\Phi_{\gamma,u,v}(z;\tau)\) continues meromorphically to
\(c\tau+d\in \CC\sm \RR_{\le0}\), where \((c,d)\) is the bottom
row of \(\gamma\). Its zeros and poles in \(z\) lie in
\(\mathbb Z\tau+\mathbb Z\). In particular, if \(c\tau+d>0\) and
\(z\notin\mathbb Z\tau+\mathbb Z\), then
\(\Phi_{\gamma,u,v}(z;\tau)\) is finite and nonzero.

Choose an oriented basis \((\beta_1,\beta_2)\) of \(J\) with
\(\beta_2\) totally positive. Dividing the lattices and arguments by
\(\beta_2\), we write

$$
J=\mathbb Z\tau+\mathbb Z,
\qquad I=\mathbb Z(n\tau+k)+\mathbb Zm,
\qquad n,m>0,\quad k\in\mathbb Z.
$$

Put \(\tau_I=(n\tau+k)/m\), and let
\(\gamma_J=\begin{psmallmatrix}a_J&b_J\\c_J&d_J\end{psmallmatrix}\) and
\(\gamma_I=\begin{psmallmatrix}a_I&b_I\\c_I&d_I\end{psmallmatrix}\)
represent multiplication by \(\varepsilon\) on these bases. Then

$$
\gamma_I\begin{pmatrix}n&k\\0&m\end{pmatrix}
=\begin{pmatrix}n&k\\0&m\end{pmatrix}\gamma_J,
\qquad c_I\tau_I+d_I=c_J\tau+d_J,
\qquad \gamma_I\tau_I=\frac{n(\gamma_J\tau)+k}{m}.
$$

At the real fixed points, both automorphy factors equal
\(\varepsilon>1\), so both fixed points are attractive. In the
following product identity we regard \(\tau\) as a complex variable;
the matrix identities above remain valid.

\Needspace{10\baselineskip}
\begin{lemma}[Analytic distribution]\label{lem:analytic-distribution}
For \(z\in\mathbb C\) and \(u\in\mathbb Z\), put

$$
A_i=\left\lceil\frac{u-i}{n}\right\rceil,
\qquad B_{ij}=\left\lceil\frac{-d_Ji+c_Jj}{n}\right\rceil.
$$

Near the attractive fixed point, we have the meromorphic identity

$$
\Phi_{\gamma_J,u,0}(z;\tau)=
\prod_{i=0}^{n-1}\prod_{j=0}^{m-1}
\Phi_{\gamma_I,A_i,B_{ij}}
\left(\frac{z+i\tau+j}{m};\frac{n\tau+k}{m}\right).
$$
\end{lemma}

\Needspace{9\baselineskip}
\begin{proof}
For \(\operatorname{Im}\tau>0\), we first multiply the numerator
factors over \(j\):

$$
\begin{aligned}
&\prod_{i=0}^{n-1}\prod_{j=0}^{m-1}
\left(\ee\left(\frac{z+i\tau+j}{m}+A_i\tau_I\right);\ee(\tau_I)\right)_\infty\\
&\quad=\prod_{i=0}^{n-1}\prod_{h\ge A_i}
\left(1-\ee(z+(i+nh)\tau+kh)\right)\\
&\quad=\prod_{\ell\ge u}(1-\ee(z+\ell\tau))
=(\ee(z+u\tau);\ee(\tau))_\infty.
\end{aligned}
$$

For the first equality we used
\(\prod_{j=0}^{m-1}(1-\ee(j/m)X)=1-X^m\). For the second, we
omit the integral term \(kh\) inside \(\ee\) and collect the
integers \(\ell\ge u\) according to \(\ell\equiv i\pmod n\).
If \(A_i<0\), there are only finitely many additional factors
before the convergent tail.

For the denominator put \(t=\gamma_J\tau\). Then
$$
 \frac{z+i\tau+j}{c_J\tau+d_J}
 =\frac{z}{c_J\tau+d_J}+(d_Ji-c_Jj)t-b_Ji+a_Jj.
$$
The coordinate map
\((i,j)\mapsto(d_Ji-c_Jj,-b_Ji+a_Jj)\) represents
multiplication by \(\varepsilon^{-1}\). Since
\(\varepsilon I=I\), multiplication by
\(\varepsilon^{-1}\) induces a permutation of \(J/I\).
Adding \(B_{ij}(n,k)\) puts the first coordinate in
\(\{0,\ldots,n-1\}\). On reducing the second coordinate modulo
\(m\), we therefore obtain each pair \((\ell,s)\) in
\(\{0,\ldots,n-1\}\times\{0,\ldots,m-1\}\) exactly once.
We now apply the numerator calculation with \(z\) replaced by
\(z/(c_J\tau+d_J)\), \(\tau\) by \(t\), and \(u=0\).
All the numerator indices are then zero, so the denominator equals
\((\ee(z/(c_J\tau+d_J));\ee(t))_\infty\), as required.
Both automorphy factors are positive at the
attractive fixed point, so we may continue the identity there.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:distribution}]

Return to the real quadratic fixed point, where
\(c_J\tau+d_J=\varepsilon\). Choose a representative \(x\in K\),
taking \(x=0\) when its image in \(K/J\) is zero, and write

$$
(\varepsilon^{-1}-1)x\in u\tau+\mathbb Z,
\qquad u\in\mathbb Z.
$$

Apply the analytic distribution identity with
\(z=x\). The factors on the right are indexed by
$$
y_{ij}=\frac{x+i\tau+j}{m},
\quad 0\le i<n,\quad0\le j<m,
$$

which represent the lifts of \(x\) modulo \(I\), divided by \(m\).
We order each orbit by multiplication by \(\varepsilon^{-1}\).
If \((i',j')\) follows \((i,j)\), let \(h\in\mathbb Z\) be
the first coordinate of the lattice difference:
$$
\varepsilon^{-1}y_{ij}-y_{i'j'}\in h\tau_I+\mathbb Z.
$$
Comparing coefficients of \(\tau\) gives
\(u+d_Ji-c_Jj=i'+nh\). Taking ceilings, we obtain
$$
A_{i'}=\left\lceil\frac{u-i'}{n}\right\rceil=B_{ij}+h.
$$
For an orbit with successive representatives
\(y_0,\ldots,y_{r-1}\), let \(A_j,B_j\) be the indices
of the factor corresponding to \(y_j\). We rewrite this factor
with argument \(\varepsilon^{-j}y_0\), arranging that its
denominator index equals the next factor's numerator index, so that the cocycle formula
applies. Set \(y_r=y_0\), \(A_r=A_0\), and put
$$
 \varepsilon^{-j}y_0-y_j\in p_j\tau_I+\mathbb Z,
 \qquad p_j\in\mathbb Z,
 \qquad p_0=0.
$$
These integers are unique because \(\tau_I\) is irrational. Since
\(\varepsilon^{-1}y_j-y_{j+1}\in h_j\tau_I+\mathbb Z\), we have
$$
 \varepsilon^{-1}(\varepsilon^{-j}y_0-y_j)
       \in(p_{j+1}-h_j)\tau_I+\mathbb Z.
$$
Moving the argument from \(y_j\) to
\(\varepsilon^{-j}y_0\) replaces the numerator index
\(A_j\) by \(A_j-p_j\), and the denominator index
\(B_j\) by \(B_j-(p_{j+1}-h_j)\). Since
\(B_j+h_j=A_{j+1}\), the latter is
\(A_{j+1}-p_{j+1}\). Using the translation formulas of
\cite[Section~2.2, before Equation~(16)]{RW26}, we obtain directly
$$
 \Phi_{\gamma_I,A_j,B_j}(y_j;\tau_I)
 =\Phi_{\gamma_I,\,A_j-p_j,\,A_{j+1}-p_{j+1}}
       (\varepsilon^{-j}y_0;\tau_I).
$$
The indices now match. Since \(A_r=A_0\), the iterated cocycle
formula~\cite[Equation~(18)]{RW26} gives
$$
 \prod_{j=0}^{r-1}\Phi_{\gamma_I,A_j,B_j}(y_j;\tau_I)
 =\Phi_{\gamma_I^r,A_0,A_0-p_r}(y_0;\tau_I).
$$

For a nonzero orbit, \(y_0\notin\mathbb Z\tau_I+\mathbb Z\).
The relation \((\varepsilon^{-r}-1)y_0\in p_r\tau_I+\mathbb Z\)
allows us to shift both indices by \(p_r-A_0\),
using~\cite[Equation~(16)]{RW26}, and obtain

$$
\Phi_{\gamma_I^r,p_r,0}(y_0;\tau_I)
=\mu_{I,\varepsilon^r}^{-1}E_{I,\varepsilon^r}(my_0).
$$

Every canceled factor is nonzero, since a vanishing factor would put
\(y_0\) in \(\mathbb Z\tau_I+\mathbb Z\). Here \(my_0\) represents the original orbit in \(\pi^{-1}(x)\).

It remains to consider the zero orbit. It occurs when \(x=0\),
so \(u=0\), and consists of \((i,j)=(0,0)\). Here
\(A_0=B_{00}=0\), and we must evaluate
\(\Phi_{\gamma_I,0,0}(0;\tau_I)\) without shifting its indices.

With \(\tau_I\) temporarily in the upper half-plane, let the first
argument tend to zero in the defining product. Applying the eta
transformation law, with the convention of~\cite[Section~1, after
Equation~(2)]{RW26}, we get

$$
\begin{aligned}
\Phi_{\gamma_I,0,0}(0;\tau_I)
&=(c_I\tau_I+d_I)
\frac{(\ee(\tau_I);\ee(\tau_I))_\infty}
     {(\ee(\gamma_I\tau_I);\ee(\gamma_I\tau_I))_\infty}\\
&=\mu_{\gamma_I}^{-1}\sqrt{c_I\tau_I+d_I}
\exp\left(\frac{\pi i}{12}(\gamma_I\tau_I-\tau_I)\right).
\end{aligned}
$$

We can now continue the right side to the real fixed point, obtaining

$$
\Phi_{\gamma_I,0,0}(0;\tau_I)
=\mu_{I,\varepsilon}^{-1}\varepsilon^{1/2}
=\mu_{I,\varepsilon}^{-1}E_{I,\varepsilon}(0).
$$

Repeating the calculation with \(\gamma_J\), we get
\(\mu_{J,\varepsilon}^{-1}E_{J,\varepsilon}(0)\) on the left side
of the product identity at zero.

Finally, the automorphy factor of \(\gamma_I^s\) at \(\tau_I\)
is \(\eps^s>0\). The square roots in the eta cocycle
therefore multiply without a sign, giving
$$
 \mu_{I,\eps^r}=\mu_{I,\eps}^{r}.
$$

Let \(\mathcal R_x\) contain one representative of each
\(\eps\)-orbit in \(\pi^{-1}(x)\), and put \(d=|J/I|\).
Multiplying over all orbits and using
\(\sum_{y\in\mathcal R_x}r_y=d\), we obtain
$$
 \mu_{J,\eps}^{-1}E_{J,\eps}(x)
 =\mu_{I,\eps}^{-d}
   \prod_{y\in\mathcal R_x}E_{I,\eps^{r_y}}(y).
$$
This is \eqref{eq:distribution1}. The product is independent
of the choice of orbit representatives, since
\(E_{I,\eps^{r_y}}\) is invariant under multiplication
by \(\eps\).

For part~(ii), the definition of \(J\) gives
$$
 I\subseteq J\subseteq(\eps-1)^{-1}I,
 \qquad J/I=H.
$$
Multiplication by \(\eps\) fixes \(J/I\) and preserves \(I\),
so \(\eps J=J\).
For \(x\in G_{I,\eps}\), the fibre over \(\pi(x)\) is
\(x+H\), and every point of this fibre is fixed by \(\eps\).
Thus all its orbits have length one. Applying
\eqref{eq:distribution1} at \(\pi(x)\), with \(d=|H|\), gives
$$
 \frac{\mu_{I,\eps}^{|H|}}{\mu_{J,\eps}}
 E_{J,\eps}(\pi(x))
 =\prod_{u\in H}E_{I,\eps}(x+u),
$$
which is \eqref{eq:distribution2}.
\end{proof}

\section{Homothety and the two real embeddings}
\label{sec:mixed-homothety}

\emph{Change of basis.}
We first verify that the definition of \(E\) is independent of the
basis and representative. For the homothety calculation below, we
allow oriented bases whose second vector is positive only at the
selected embedding. Dividing the lattice and arguments by the second basis vector, write
the normalized basis as \((\tau_0,1)\). Let \(\gamma\)
represent multiplication by \(\varepsilon\). The bottom row
\((c,d)\) satisfies \(c\tau_0+d=\varepsilon>0\), even
when \(c<0\), so the continuation statement recalled at the
beginning of Appendix A applies.

For \(0\ne x\in G_{I,\varepsilon}\), choose a representative and write
\(\varepsilon^{-1}x=r_1\tau_0+r_2\), with
\(r=(r_1,r_2)\in\mathbb Q^2\setminus\mathbb Z^2\).
Since \(r\gamma-r\in\mathbb Z^2\), the quotient
$$
 \frac{(\ee(r_1\tau+r_2);\ee(\tau))_\infty}
 {(\ee(r_1\gamma\tau+r_2);\ee(\gamma\tau))_\infty}
 =\Phi_{\gamma,\,r_1-(r\gamma)_1,\,0}
       ((r\gamma)_1\tau+(r\gamma)_2;\tau)
$$
continues to \(\tau_0\), with argument \(x\) on the right.
The first index of \(\Phi\) above is the first
coordinate of \((\varepsilon^{-1}-1)x\). Thus the continued
quotient at \(\tau_0\) equals
\(\mu_\gamma^{-1}E_{I,\varepsilon}(x)\).
Replacing \(r\) by an integral translate introduces only finite
Pochhammer factors. They are nonzero at \(\tau_0\) because \(x\notin I\),
and their quotient at \(\tau\) and \(\gamma\tau\) tends to one. Since these
translations change \(x\) by all elements of \(\varepsilon I=I\),
this proves independence of the representative.

Changing the basis by \(A\in\mathrm{SL}_2(\mathbb Z)\) replaces
\(\tau,r,\gamma\) by \(A\tau,rA^{-1},A\gamma A^{-1}\).
By the defining formula for \(\Phi\), the quotient above is multiplied by
$$
 \frac{\Phi_{A,0,0}(r_1\gamma\tau+r_2;\gamma\tau)}
 {\Phi_{A,0,0}(r_1\tau+r_2;\tau)}.
$$
The automorphy factor of \(A\) at \(\tau_0\) is the ratio of the
second vectors of the two bases, so it is positive. The numerator
and denominator therefore continue to finite nonzero values there;
they are equal because \(\gamma\tau_0=\tau_0\). We also have
\(\mu_{A\gamma A^{-1}}=\mu_\gamma\) by the eta cocycle: all square
roots have positive limiting values. Hence the value of \(E\) is
unchanged. At zero, independence follows from the prescribed value
\(E_{I,\varepsilon}(0)=\sqrt\varepsilon\).

\begin{proposition}\label{lem:mixed-homothety}
For \(\alpha\in K^\times\) and \(0\ne x\in G_{I,\varepsilon}\),
$$
 E_{\alpha I,\varepsilon}(\alpha x)=
 \begin{cases}
 E_{I,\varepsilon}(x),&\alpha>0, \alpha'>0,\\
 E_{I,\varepsilon}(-x),&\alpha<0, \alpha'<0,\\
 E_{I,\varepsilon}(x)^{-1},&\alpha>0, \alpha'<0,\\
 E_{I,\varepsilon}(-x)^{-1},&\alpha<0, \alpha'>0.
 \end{cases}
$$
At zero, \(E_{\alpha I,\varepsilon}(0)=E_{I,\varepsilon}(0)=\sqrt\varepsilon\).
\end{proposition}

\begin{proof}
For \(\alpha,\alpha'>0\), multiplying both basis vectors by \(\alpha\) leaves the
normalized lattice and argument unchanged, proving the first formula.
For \(\alpha>0>\alpha'\), take an admissible basis \((\beta_1,\beta_2)\) of
\(I\). Then \((-\alpha\beta_1,\alpha\beta_2)\) is an oriented basis of
\(\alpha I\), with second vector positive at the chosen embedding.
Normalizing leaves the argument unchanged and reverses the first
basis vector. We show that this inverts the value.

Put
\(\Delta=\operatorname{diag}(-1,1)\), and suppose
\((\varepsilon^{-1}-1)x=m\tau_0+n\).
In the basis \((-\tau_0,1)\), the indices are \((-m,0)\).
Using the reflection formula following~\cite[Equation~(16)]{RW26}
and then shifting both indices down by one, we get
$$
 \Phi_{\Delta\gamma\Delta,-m,0}(x;-\tau_0)
 =\Phi_{\gamma,m+1,1}(x;\tau_0)^{-1}
 =\Phi_{\gamma,m,0}(x;\tau_0)^{-1}.
$$
No canceled factor vanishes, since \(x\notin\mathbb Z\tau_0+\mathbb Z\).
Conjugating the eta transformation law, using
\(\eta(-\overline\tau)=\overline{\eta(\tau)}\), we get
\(\mu_{\Delta\gamma\Delta}=\mu_\gamma^{-1}\).
Thus reversing the first basis vector replaces \(E(x)\) by its inverse,
which proves the third formula. The other two follow on replacing
\(\alpha\) and \(x\) by \(-\alpha\) and \(-x\).
\end{proof}

\subsection{A unit of negative norm}
\label{sec:half-period-positivity}
The case \(\nu<-1\) of the following lemma supplies the positivity
needed in the \(t=1\) case of Stark reciprocity. Mixed-sign homothety
gives, for a nonzero class \(x\) fixed by such a \(\nu\),
$$
 E_{I,\nu^2}(x)=E_{I,\nu^2}(-x)^{-1}
              =\overline{E_{I,\nu^2}(x)}.
$$
The lemma strengthens this reality statement to positivity.

\begin{lemma}\label{lem:half-period-positivity}
\label{lem:positive-half-period}
Suppose that \(\nu I=I\), \(\operatorname{Nm}(\nu)=-1\), and
\(|\nu|>1\). Then \(\mu_{I,\nu^2}=1\). Moreover, if
\(0\ne x\in K/I\) satisfies \(\nu x=x\), then
$$
 E_{I,\nu^2}(x)=1\quad\text{if }\nu>1,
 \qquad E_{I,\nu^2}(x)>0\quad\text{if }\nu<-1.
$$
These assertions about the values remain true with \(\nu^2\) replaced
by any positive power of \(\nu^2\).
\end{lemma}

\begin{proof}
Normalize an oriented basis to \((\tau_0,1)\), with second vector
positive at both embeddings. Let \(A\) represent multiplication by
\(|\nu|\), and write \(x=r_1\tau_0+r_2\), where
\(r\in\mathbb Q^2\setminus\mathbb Z^2\). Thus \(\det A=-1\),
and \(rA\equiv r\pmod{\mathbb Z^2}\) when \(\nu>0\), whereas
\(rA\equiv-r\pmod{\mathbb Z^2}\) when \(\nu<0\). To factor
the period \(\nu^2\) into two determinant-one transformations, put
$$
 \Delta=\operatorname{diag}(-1,1),\qquad \gamma=\Delta A,
 \qquad
 s=\begin{cases}(-r_1,r_2),&\nu>0,\\(r_1,-r_2),&\nu<0.\end{cases}
$$
The coordinates \(s\) represent \(x\) in the basis
\((-\tau_0,1)\) when \(\nu>0\), and \(-x\) when \(\nu<0\).
The two matrices \(\gamma,A\Delta\in\mathrm{SL}_2(\mathbb Z)\)
satisfy
$$
 \begin{gathered}
 \gamma\tau_0=-\tau_0,\qquad A\Delta(-\tau_0)=\tau_0,
 \qquad (A\Delta)\gamma=A^2,\\
 rA\Delta-s\in\mathbb Z^2,\qquad s\gamma-r\in\mathbb Z^2.
 \end{gathered}
$$
The automorphy factor of \(\gamma\) at \(\tau_0\), and
that of \(A\Delta\) at \(-\tau_0\), both equal \(|\nu|\).
Since \(A\Delta=\Delta\gamma\Delta\),
we can conjugate the eta transformation law to obtain
\(\mu_{A\Delta}=\mu_\gamma^{-1}\). The square roots in the eta
cocycle for \((A\Delta)\gamma=A^2\) multiply without a sign, and
therefore \(\mu_{I,\nu^2}=1\).

Consider
$$
 F(\tau)=
 \frac{(\ee(r_1\tau+r_2);\ee(\tau))_\infty}
 {(\ee(s_1\gamma\tau+s_2);\ee(\gamma\tau))_\infty}
 =\Phi_{\gamma,\,r_1-(s\gamma)_1,\,0}
             ((s\gamma)_1\tau+(s\gamma)_2;\tau).
$$
The indices are integral because \(s\gamma-r\in\mathbb Z^2\).
The first argument of \(\Phi\) in the displayed expression for
\(F\) satisfies
$$
 (s\gamma)_1\tau_0+(s\gamma)_2
       \equiv x\pmod{\mathbb Z\tau_0+\mathbb Z}.
$$
Since the automorphy factor is positive and \(x\notin I\),
\(F(\tau_0)\) is finite and nonzero.
The same argument, with \(r,s\) interchanged and
\(\gamma\) replaced by \(A\Delta\), shows that the second
quotient below has a finite nonzero continuation to \(-\tau_0\).
We now factor the quotient for \(A^2\) into these two quotients:
$$
 E_{I,\nu^2}(x)=F(\tau_0)
 \left.
 \frac{(\ee(s_1w+s_2);\ee(w))_\infty}
 {(\ee(r_1A\Delta w+r_2);\ee(A\Delta w))_\infty}
 \right|_{w=-\tau_0}.
$$
It remains to evaluate the second factor. We have
\(A\Delta(-\tau)=-\gamma\tau\). If \(\nu>0\), we use the
extended Pochhammer convention of~\cite[Appendix~A.1]{RW26},
\((z;q^{-1})_\infty=(zq;q)_\infty^{-1}\) to write the quotient at
\(w=-\tau\) as
$$
 F(\tau)^{-1}
 \frac{1-\ee(r_1\tau+r_2)}
      {1-\ee(s_1\gamma\tau+s_2)}.
$$
At \(\tau_0\), the numerator and denominator of the finite quotient
are equal and nonzero, because
\(s_1(-\tau_0)+s_2=r_1\tau_0+r_2\notin\mathbb Z\).
It follows that \(E_{I,\nu^2}(x)=1\).

If \(\nu<0\), the second factor at \(w=-\tau\) is instead
\(\overline{F(\overline\tau)}\). Indeed, using the same convention,
we have
$$
 \overline{(\ee(a\overline\tau+b);\ee(\overline\tau))_\infty}
 =\frac{1}{(\ee((1-a)\tau-b);\ee(\tau))_\infty},
 \qquad a,b\in\mathbb R.
$$
Consequently \(E_{I,\nu^2}(x)=|F(\tau_0)|^2>0\).
Finally, apply \eqref{eq:power} to obtain the assertions for positive
powers of~\(\nu^2\).
\end{proof}

\end{document}